\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{hyperref}

\definecolor{ink}{HTML}{1C344B}
\definecolor{teal}{HTML}{006466}
\definecolor{sea}{HTML}{00766C}
\definecolor{rust}{HTML}{B75024}
\definecolor{dusk}{HTML}{536883}
\definecolor{paperblue}{HTML}{E7EEF4}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  pdfauthor={Chaya Keller and Shira Zerbib},
  pdftitle={A tight (p,2)-theorem for axis-parallel boxes}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathcal R}
\newcommand{\RR}{\mathbb R}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\arr}[1]{\mathrel{\xrightarrow{#1}}}
\newcommand{\lab}{\ell}
\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\M}{\mathcal M}
\newcommand{\Part}{\mathcal P}
\newcommand{\cube}{[0,1)^d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HD}{\operatorname{HD}^{\mathrm{box}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\vspace{-1.45cm}\bfseries\LARGE A tight $(p,2)$-theorem for axis-parallel boxes}
\author{Chaya Keller\thanks{Institute for the Theory of Computing, Faculty of Computer and Information Science, Ben-Gurion University of the Negev, Be'er Sheva 84105, Israel, and School of Computer Science, Ariel University, Israel. \href{mailto:chayak@bgu.ac.il}{\texttt{chayak@bgu.ac.il}}}
\and Shira Zerbib\thanks{Department of Mathematics, Iowa State University, Ames, IA 50011, USA. \href{mailto:zerbib@iastate.edu}{\texttt{zerbib@iastate.edu}}.
Shira Zerbib was supported in part by NSF CAREER award \mbox{DMS-2336239}, Simons Foundation award \mbox{MP-TSM-00002629}, and the Scott Hanna Professorship at Iowa State University.}}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
The Hadwiger--Debrunner number $\HD_d(p,2)$ is the least integer $m$ such that every finite family of axis-parallel boxes in $\RR^d$ with no $p$ pairwise disjoint members can be pierced by $m$ points. We show that for every fixed $d\ge2$,
\[
               \HD_d(p,2)=\Theta_d\bigl(p(\log p)^{d-2}\bigr).
\]
In particular, every finite family of axis-parallel rectangles in the plane with no $p$ pairwise disjoint members can be pierced by $O(p)$ points. This answers a question of Gy\'arf\'as and Lehel from 1985.

We also show that every intersection graph of $n$ axis-parallel boxes in $\RR^d$ contains a clique or an independent set of size $\Omega_d(\sqrt n/(\log n)^{(d-2)/2})$, and that this bound is tight. For $\log n\le w\le n$, we determine up to constant factors the largest possible chromatic and fractional chromatic numbers of such graphs with clique number at most $w$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{matching} in a finite family $\F$ of nonempty sets is a subfamily of pairwise disjoint sets. A \emph{piercing set} for $\F$ is a set of points meeting every member of $\F$. We denote by $\nu(\F)$ the maximum size of a matching in $\F$ and by $\tau(\F)$ the minimum size of a piercing set for $\F$. Clearly, $\nu(\F)\le\tau(\F)$.

A \emph{box} in $\RR^d$ is a product of $d$ nonempty intervals. We call boxes in the plane \emph{rectangles}. How many points suffice to pierce a family of boxes with no $k+1$ pairwise disjoint members? Write
\[
 f_d(k)=\max\{\tau(\F):\F\text{ is a finite family of boxes in }\RR^d,\ \nu(\F)\le k\}.
\]
In the terminology of Hadwiger and Debrunner~\cite{hd}, a family has the \emph{$(p,2)$-property} if among every $p$ of its members some two intersect. Thus the Hadwiger--Debrunner number for boxes is $\HD_d(p,2)=f_d(p-1)$. The case $p=2$ is immediate, since pairwise intersecting intervals have a common point and we can apply this fact in each coordinate.

For intervals, Gallai's theorem~\cite{hs} gives $f_1(k)=k$. Already in the plane, five rectangles whose intersection graph is a cycle have matching number $2$ and piercing number $3$~\cite{gl}. In 1965, Wegner~\cite{wegner} conjectured that $f_2(k)\le 2k-1$ for all $k\ge1$. In 1985, Gy\'arf\'as and Lehel~\cite{gl} asked whether $f_2(k)=O(k)$.

Ajwani, Gajjala, Raman and Ray~\cite{ajwani} recently disproved Wegner's conjecture. In fact, for every $\eps>0$ there are families of rectangles with $\tau(\F)\ge(5/2-\eps)\nu(\F)$~\cite{ajwani,bal}. On the other hand, K\'arolyi~\cite{karolyi} proved that $f_2(k)=O(k\log k)$. Correa, Feuilloley, P\'erez-Lantero and Soto~\cite{cfps} improved this bound to $O(k(\log\log k)^2)$, and Rao, Eom and Kim~\cite{rek} further improved it to $O(k\log\log k\,\log\log\log k)$. We answer the question of Gy\'arf\'as and Lehel.

\begin{theorem}\label{thm:main}
There is an absolute constant $c<15\,468$ such that every finite family $\F$ of axis-parallel rectangles in the plane satisfies
\[
                          \tau(\F)\le c\,\nu(\F).
\]
\end{theorem}

Together with the example of $k$ pairwise disjoint rectangles, this gives $f_2(k)=\Theta(k)$, or equivalently $\HD_2(p,2)=\Theta(p)$. The best possible value of $c$ remains open.

In higher dimensions, projecting onto each coordinate axis and taking the product of the resulting piercing sets gives $f_d(k)\le k^d$, as observed by Gy\'arf\'as and Lehel~\cite{gl}. K\'arolyi~\cite{karolyi} proved that $f_d(k)=O_d(k(\log k)^{d-1})$. His argument incurs a factor of order $\log k$ for each dimension beyond the plane. Thus the bounds of Correa et al.~\cite{cfps} and Rao, Eom and Kim~\cite{rek} give, respectively,
\[
 O_d\bigl(k(\log k)^{d-2}(\log\log k)^2\bigr)
 \quad\text{and}\quad
 O_d\bigl(k(\log k)^{d-2}\log\log k\,\log\log\log k\bigr).
\]
For related results on piercing and packing boxes see~\cite{akopyan,caoduro,chanhp,chen,csz,fk,nielsen}.

For many years it was open whether $f_d(k)/k$ is unbounded for any fixed $d$~\cite{eckhoff}. Tomon~\cite{Tomon} proved that for every $d\ge3$,
\[
               f_d(k)=\Omega_d\left(k\left(\frac{\log k}{\log\log k}\right)^{d-2}\right).
\]
We improve this lower bound by a factor of $(\log\log k)^{d-2}$. Together with Theorem~\ref{thm:main} and K\'arolyi's argument this determines the order of $f_d(k)$ in every dimension.

\begin{theorem}\label{thm:boxes}
For every fixed $d\ge3$,
\[
 f_d(k)=\Theta_d\bigl(k(\log k)^{d-2}\bigr)
 \qquad\text{and}\qquad
 \HD_d(p,2)=\Theta_d\bigl(p(\log p)^{d-2}\bigr).
\]
\end{theorem}

In particular, $f_3(k)=\Theta(k\log k)$. Throughout the paper logarithms are natural unless indicated otherwise.

\subsection{Ramsey numbers and coloring}\label{sec:graphintro}

The \emph{depth} of $\F$, denoted by $\dep(\F)$, is the largest number of members of $\F$ containing a common point. If $G$ is the intersection graph of a family $\F$ of boxes, then
\[
                  \alpha(G)=\nu(\F)\qquad\text{and}\qquad
                  \omega(G)=\dep(\F).
\]
Indeed, every clique has a common point by the Helly property of boxes. For every nonempty family $\F$ of depth $D$ we have
\begin{equation}\label{eq:count}
              \frac{|\F|}{D\,\nu(\F)}\le\frac{\tau(\F)}{\nu(\F)},
\end{equation}
since each point of a piercing set meets at most $D$ members. In the plane we first bound the left-hand side by a constant. We then apply this bound to rectangles with suitable multiplicities and round a fractional piercing. In higher dimensions we construct families for which the left-hand side has order $(\log\nu(\F))^{d-2}$. The same construction gives sharp bounds for two problems on intersection graphs of boxes.

Let $N_d(k,w)$ be the largest size of a family of boxes in $\RR^d$ with matching number at most $k$ and depth at most $w$. Thus $N_d(k,w)+1$ is the least number of boxes that forces $k+1$ pairwise disjoint boxes or $w+1$ boxes with a common point. By~\eqref{eq:count}, $N_d(k,w)\le w f_d(k)$. In the plane, $k$ disjoint groups of $w$ rectangles, each group having a common point, show that this bound is tight up to a constant. In higher dimensions the same holds whenever $w$ is at least a fixed positive multiple of $\log k$.

\begin{theorem}\label{thm:asym}\label{eq:ramsey-two}
For every fixed $d\ge2$ and $\delta>0$, and all integers $k\ge2$ and $w\ge\delta\log k$,
\[
                N_d(k,w)=\Theta_{d,\delta}\bigl(kw(\log k)^{d-2}\bigr).
\]
For $d=2$ the estimate holds for all $k,w\ge1$.
\end{theorem}

How large a subfamily of $n$ boxes can we always find whose members are pairwise disjoint or have a common point? Let
\[
                  h_d(n)=\min_{|\F|=n}\max\{\nu(\F),\dep(\F)\},
\]
where the minimum ranges over families of boxes in $\RR^d$. Larman, Matou\v{s}ek, Pach and T\"or\H{o}csik~\cite{lmpt} proved that $h_d(n)=\Omega_d(\sqrt n/(\log n)^{(d-1)/2})$. As Tomon~\cite{Tomon} observed, the bound of Correa et al.~\cite{cfps} improves the denominator to $(\log n)^{(d-2)/2}\log\log n$.

For an upper bound, taking $\lceil\sqrt n\rceil$ disjoint groups of size at most $\lceil\sqrt n\rceil$, with a common point in each group, gives $h_d(n)=O(\sqrt n)$. For $d\ge3$, Tomon~\cite{Tomon} obtained the first $o(\sqrt n)$ bound by showing that
\[
 h_d(n)=O_d\left(\sqrt n\left(\frac{\log\log n}{\log n}\right)^{(d-2)/2}\right).
\]
Setting $k=w$ in Theorem~\ref{thm:asym} removes the factor $(\log\log n)^{(d-2)/2}$ and gives the matching lower bound.

\begin{theorem}\label{thm:ramsey}
For every fixed $d\ge2$,
\[
 h_d(n)=\Theta_d\left(\frac{\sqrt n}{(\log n)^{(d-2)/2}}\right).
\]
Equivalently, the least number of boxes in $\RR^d$ that forces $t$ pairwise disjoint boxes or $t$ boxes with a common point is $\Theta_d(t^2(\log t)^{d-2})$.
\end{theorem}

Thus $h_2(n)=\Theta(\sqrt n)$ and $h_3(n)=\Theta(\sqrt{n/\log n})$.

Let $\chi_d(n,w)$ be the largest chromatic number of an intersection graph of $n$ boxes in $\RR^d$ with clique number at most $w$. For rectangles, Chalermsook and Walczak~\cite{cw} proved that $\chi_2(n,w)=O(w\log w)$ for $w\ge2$. In a preliminary version of this paper posted on Hexagon on December~11, 2026, the second author proved the linear piercing bound in Theorem~\ref{thm:main} with a larger constant. Gajjala, Khan, Raman and Ray~\cite{gkrr} subsequently used the labels and marks from that proof to obtain the optimal coloring bound $\chi_2(n,w)=O(w)$.

For $d\ge3$, the theorem of Gajjala, Khan, Raman and Ray, together with the standard divide-and-conquer argument described by Tomon~\cite{Tomon}, gives $\chi_d(n,w)=O_d(w(\log n)^{d-2})$. On the other hand, Tomon~\cite{Tomon} proved that
\[
       \chi_d(n,w)=\Omega_{d,\eps}\left(w\left(\frac{\log n}{\log\log n}\right)^{d-2}\right)
\]
for every fixed $0<\eps<1$ and $C_d\log n/\log\log n\le w\le n^{1-\eps}$, where $C_d$ is sufficiently large. We show that the upper bound is tight for $\log n\le w\le n^{1-\eps}$, improving Tomon's lower bound by a factor of $(\log\log n)^{d-2}$ in this range.

In fact, our lower bound holds even for the fractional chromatic number. Recall that the \emph{fractional chromatic number} $\chi_f(G)$ of a graph $G$ is the minimum total weight of its independent sets, where the weights are nonnegative and the sets containing each vertex have total weight at least one.

\begin{theorem}\label{thm:color}
For every fixed $d\ge3$ and $\delta>0$, and all integers $1\le w\le n$ with $w\ge\delta\log(n/w)$,
\[
                  \chi_d(n,w)=\Theta_{d,\delta}\bigl(w(1+\log(n/w))^{d-2}\bigr).
\]
In particular, for every fixed $0<\eps<1$ and $\log n\le w\le n^{1-\eps}$ we have
$\chi_d(n,w)=\Theta_{d,\eps}(w(\log n)^{d-2})$.
Both estimates hold also for the maximum fractional chromatic number of the same graphs.
\end{theorem}

The upper bound holds for every $1\le w\le n$. The restriction on $w$ leaves open, in particular, the case of triangle-free intersection graphs. For infinitely many $n$, Tomon~\cite{TomonTriangle} constructed $n$ boxes in $\RR^3$ whose intersection graph is triangle-free and has independence number $O(n\log\log n/\log n)$, and hence chromatic number $\Omega(\log n/\log\log n)$.

We prove Theorems~\ref{thm:main} and~\ref{thm:boxes} in Sections~\ref{sec:plane} and~\ref{sec:boxes}, respectively. In Section~\ref{sec:ramsey} we deduce Theorems~\ref{thm:asym}--\ref{thm:color}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:plane}

We prove two inequalities. The first bounds the fractional piercing number by $(1361/3)\nu(\F)$. The second bounds the piercing number by $34.1$ times the fractional piercing number. We keep the slightly better constant in the second inequality to obtain the bound in Theorem~\ref{thm:main}.

The geometric part of the argument is the following estimate.

\begin{proposition}\label{thm:packing}
Let $A=1361/3$. If $\F$ is a finite family of axis-parallel rectangles in the plane and $\F$ has depth $D\ge 1$, then $\nu(\F)\ge |\F|/(AD)$.
\end{proposition}

Equivalently, if $G$ is the intersection graph of a family of rectangles, then $|V(G)|\le A\alpha(G)\omega(G)$. This gives the following special case of Theorem~\ref{thm:asym} with an explicit constant.

\begin{corollary}\label{cor:ramsey}
Let $A=1361/3$ and let $s,t\ge2$ be integers. Every family of more than $A(s-1)(t-1)$ axis-parallel rectangles in the plane contains $s$ pairwise disjoint members or $t$ members with a common point.
\end{corollary}

Indeed, if neither alternative holds, then $\nu(\F)\le s-1$ and $\dep(\F)\le t-1$. The result follows from Proposition~\ref{thm:packing}. The linear coloring bound of Gajjala, Khan, Raman and Ray~\cite{gkrr} also implies this corollary with an unspecified absolute constant, by taking a largest color class.

\subsection{Fractional piercing and depth}\label{sec:lp}\label{sec:fractional}

A \emph{fractional matching} in $\F$ assigns a weight $z_R\ge 0$ to each $R\in\F$ so that $\sum_{R\ni p}z_R\le 1$ for every point $p$. A \emph{fractional piercing} of $\F$ assigns nonnegative weights to finitely many points so that the sum of the weights in each $R\in\F$ is at least $1$. Let $\nu^*(\F)$ and $\tau^*(\F)$ be the maximum weight of a fractional matching and the minimum weight of a fractional piercing, respectively. It suffices to keep a representative point for each subfamily of the form $\{R\in\F:p\in R\}$. We obtain finite dual linear programs with rational coefficients, and thus
\[
                    \nu(\F)\le \nu^*(\F)=\tau^*(\F)\le \tau(\F).
\]
As Rao, Eom and Kim~\cite{rek} observed, the argument of Correa et al.~\cite{cfps} gives $\tau^*(\F)=O(k\log\log k)$, where $k=\nu(\F)$. We remove the factor $\log\log k$ by proving the following proposition. We say that rectangles are in \emph{general position} if all endpoints on each axis are distinct.

\begin{proposition}\label{prop:depth}
With $A$ as in Proposition~\ref{thm:packing}, every family $\R$ of closed bounded rectangles in general position, of depth $D$ and with no member containing another, satisfies $|\R|\le AD\nu(\R)$.
\end{proposition}

The passage from Proposition~\ref{prop:depth} to a bound on $\tau^*$ uses multiplicities. The multiplicity of a rectangle will be proportional to its weight in an optimal fractional matching. We first discard nonminimal rectangles to make sure we can separate the copies without introducing containments.

\begin{lemma}\label{lem:lp}
Proposition~\ref{prop:depth} implies that $\tau^*(\F)\le A\nu(\F)$ for every finite family $\F$ of rectangles, and hence implies Proposition~\ref{thm:packing}.
\end{lemma}

\begin{proof}
We first reduce to closed bounded rectangles. On each axis choose a point in each projection interval and in each nonempty intersection of two such intervals. Replace each interval by the closed convex hull of the chosen points it contains, retaining the original indices. This preserves the intersection graph. By the Helly property for intervals applied in both coordinates, the subfamilies with a common point are precisely the cliques of this graph. In particular, the depth and $\nu(\F)$ are unchanged. The constraints on a fractional matching are precisely the inequalities $\sum_{R\in C}z_R\le 1$ for all cliques $C$, together with nonnegativity. Thus $\nu^*(\F)$ and hence $\tau^*(\F)$ are unchanged as well.

We may assume that $\F$ is nonempty. Keeping one copy of each inclusion-minimal member preserves $\tau^*(\F)$ since every member contains a minimal member. It also preserves $\nu(\F)$, since we may replace each rectangle of a matching by a minimal member contained in it.

Since the fractional matching program has rational coefficients and a bounded feasible region, the reduced family has a rational optimal fractional matching. Write its weights as $z_R=m_R/q$, where $q$ is a positive integer and the $m_R$ are nonnegative integers. Replace each $R$ by $m_R$ copies. This gives $q\nu^*(\F)$ rectangles of depth at most $q$, since $q\sum_{R\ni p}z_R\le q$ for each $p$. A matching uses at most one copy of each rectangle and thus has size at most $\nu(\F)$.

Enlarge each copy by the same sufficiently small positive amount on each side. Disjoint rectangles remain disjoint, and intersecting rectangles now intersect in their interiors. The strict inequalities witnessing noncontainment between distinct minimal members persist. We can therefore translate the copies by small generic vectors so that all endpoints on each axis are distinct, preserving intersections and noncontainment between copies of different originals. Copies of the same rectangle still intersect and, being distinct translates of a bounded rectangle, cannot contain each other.

The depth, which equals the clique number, is still at most $q$. By Proposition~\ref{prop:depth},
\[
                    q\tau^*(\F)=q\nu^*(\F)\le Aq\nu(\F).
\]
Dividing by $q$ proves the first assertion. Finally, if $\F$ has depth $D\ge 1$, assigning weight $1/D$ to every member of $\F$ gives $|\F|/D\le \nu^*(\F)\le A\nu(\F)$, as desired.
\end{proof}

\subsection{Finding a large matching}\label{sec:label}

Let $\R$ satisfy the hypotheses of Proposition~\ref{prop:depth} and let $n=|\R|>0$. Our aim is to assign random nonnegative weights $x_R$ to the rectangles so that
\[
  \E\sum_{R\in\R}x_R=\Omega(n/D)
  \qquad\text{and}\qquad
  \E\sum_{\substack{S,T\in\R\\S\cap T\ne\varnothing}}x_Sx_T=O(n/D).
\]
A weighted form of Tur\'an's inequality will then give a matching of size $\Omega(n/D)$. We prove the inequality at the end of the argument.

Write $R=X_R\times Y_R$ for $R\in\R$. We say that $H$ \emph{crosses $T$ vertically} if
\[
                       X_H\subsetneq X_T\qquad\text{and}\qquad Y_H\supsetneq Y_T.
\]
Equivalently, $T$ crosses $H$ horizontally. If two rectangles intersect and neither contains a corner of the other, then they cross. Indeed, on some axis the projection of the first rectangle strictly contains that of the second, and on the other axis the reverse inclusion holds.

Suppose we select each rectangle independently with probability $1/D$. At most $4D$ rectangles contain a corner of a given rectangle, so the expected number of pairs of this type is at most $4n/D$. For crossings the same estimate fails. For example, take $m$ pairwise disjoint vertical rectangles and $m$ pairwise disjoint horizontal rectangles, with each vertical rectangle crossing every horizontal rectangle. The depth is $2$, and the expected number of selected crossing pairs is $m^2/4$.

In this example we could choose all the vertical rectangles or all the horizontal ones with equal probability. For a general family we use the partial order given by vertical crossings. We divide a unit of weight on each rectangle among labels in $[0,D)$ so that all the labels of a vertical crosser precede those of the rectangle it crosses, allowing equality. A single random point of $[0,D)$ will determine the weights $x_R$.

There are two difficulties. First, a short interval of labels may still contain many rectangles through one point. We subdivide the label interval repeatedly, removing some of the weight at each scale until the remaining depth is bounded by a constant times the length of the interval. When we remove weight from a rectangle, we mark two points on it. Most of its crossings can then be counted by considering the rectangles through one of these points.

Second, a rectangle may meet rectangles removed at many different scales. A constant bound at each scale would cost us a factor equal to the number of scales. We therefore assign part of the weight of a surviving rectangle to a scale as soon as we need it to account for crossings there. The sum of the assigned weights is at most one. Lemma~\ref{lem:propagate} gives the geometric reason why these assignments do not create too many new crossings.

\paragraph{Ordering the labels.}

Fix an integer $N\ge 1$ and let $\eps=D/2^N$. For each $W=D,D/2,\ldots,\eps$, partition $[0,D)$ into intervals $[a,a+W)$ with $a$ a multiple of $W$. We call $W$ a \emph{scale} and the intervals \emph{cells of width $W$}. We modify the decomposition of Chalermsook and Walczak~\cite{cw} to allow comparisons between rectangles with labels in consecutive cells.

The labels are the left endpoints of the cells of width $\eps$. Let $v_R(I)$ be the weight of $R$ with labels in $I$, and let $F(a)$ be the vector whose coordinate at $R$ is the weight of $R$ with labels less than $a$. Thus $v_R([0,D))=1$ and $v(I)=(v_R(I))_{R\in\R}=F(b)-F(a)$ for $I=[a,b)$. For a nonnegative vector $f=(f_R)_{R\in\R}$ write
\[
       D_f(x,y)=\sum_{R\ni(x,y)} f_R,\qquad
       d_R(f)=\max_{x\in X_R}\min_{y\in Y_R}D_f(x,y).
\]
Thus $d_R(f)$ is the largest value of the minimum depth along a vertical segment joining the bottom and top sides of $R$. On each axis it suffices to consider one point for each membership pattern in the projection intervals. In particular, $d_R$ is a finite maximum of finite minima of linear functions of $f$, and is continuous.

\begin{lemma}\label{lem:adjacent}
We can distribute the unit of weight on each rectangle among the labels so that if $H$ crosses $T$ vertically, no label of positive weight on $H$ exceeds a label of positive weight on $T$. Moreover, for every cell $I=[a,b)$,
\begin{equation}\label{eq:cell}
            v_R(I)>0\quad\Longrightarrow\quad
            d_R(F(a))\ge a,\qquad d_R(F(b))\le b.
\end{equation}
\end{lemma}

\begin{proof}
We first establish~\eqref{eq:cell}. It holds for $[0,D)$ by the definition of depth. Suppose we have distributed the weights among the cells of width $W>\eps$. Fix such a cell $I=[a,b)$ and let $m$ be its midpoint. We have to decide how much of $v_R(I)$ to put in the left half for each $R$. On the box $0\le f_R\le v_R(I)$ consider the continuous map
\[
               f\longmapsto \biggl(
          \min\{v_R(I),\max\{0,f_R+m-d_R(F(a)+f)\}\}\biggr)_{R\in\R}.
\]
By Brouwer's fixed point theorem this map has a fixed point $f$. Assign $f_R$ to the left half and $v_R(I)-f_R$ to the right half. Then $F(m)=F(a)+f$. If $f_R>0$, the fixed point equation gives $d_R(F(m))\le m$, and if $f_R<v_R(I)$, it gives $d_R(F(m))\ge m$. These are precisely the new inequalities in~\eqref{eq:cell}.

If $H$ crosses $T$ vertically, then $d_H(f)\le d_T(f)$ for every $f$, since for $T$ the maximum is over a larger interval and the minimum over a smaller one. To break ties, choose numbers $b_R\in(0,D)$ strictly increasing with the width of $R$. Carry out all the splits with
\[
                   d_R^\gamma(f)=(1-\gamma)d_R(f)+\gamma b_R
                   \qquad(0<\gamma<1)
\]
in place of $d_R(f)$. The inequalities at $[0,D)$ still hold and $d_H^\gamma(f)<d_T^\gamma(f)$. If $H$ had positive weight in the right half and $T$ in the left half of the same cell, we would have
\[
                   d_H^\gamma(F(m))\ge m\ge d_T^\gamma(F(m)),
\]
a contradiction. Considering the first split separating any two distinct labels gives the required order. There are only finitely many cells. Let $\gamma$ tend to $0$ along a subsequence on which all the weights converge. Every positive limiting weight is eventually positive, so the order is preserved and~\eqref{eq:cell} follows by continuity.
\end{proof}

\paragraph{Witnesses for crossings.}
For $I=[a,b)$ and $v_R(I)>0$ choose a \emph{witness} $\xi_R\in X_R$ such that $D_{F(a)}(\xi_R,y)\ge a$ for every $y\in Y_R$. Also, for each $x\in X_R$ choose $\zeta_R(x)\in Y_R$ with $D_{F(b)}(x,\zeta_R(x))\le b$. These choices depend on $I$. Applying both inequalities at $(\xi_R,\zeta_R(\xi_R))$ gives $v_R(I)\le b-a$.

Suppose that $H$ crosses $T$ vertically and that $H,T$ have positive weight in cells $I=[a,a+W)$ and $J$, respectively, where $J=I$ or $J$ is the next cell of width $W$ to the right. Let $h=1$ or $h=2$, respectively. Since $\xi_H\in X_T$ and $\zeta_T(\xi_H)\in Y_H$, we can use the witnesses for $H$ and $T$ at the same point $p=(\xi_H,\zeta_T(\xi_H))$. We obtain
\begin{equation}\label{eq:virtual}
       \max\{D_{v(I)}(p),D_{v(J)}(p)\}
       \le D_{F(a+hW)}(p)-D_{F(a)}(p)\le hW.
\end{equation}

Fix $T$ and let
\[
       E_I(T)=\{\xi_H:H\text{ crosses }T\text{ vertically},\ v_H(I)>0\}.
\]
For each $x\in E_I(T)$, the rectangles $U$ with $Y_U\supseteq Y_T$ and $x\in X_U$ have total weight in $I$ at most $hW$, since they all contain $(x,\zeta_T(x))$. At any abscissa $z$, the rectangles $H$ crossing $T$ vertically with $z\in X_H$ therefore have total weight in $I$ at most $2hW$. Indeed, each such $X_H$ with $v_H(I)>0$ contains both $z$ and $\xi_H$, and hence contains the nearest member of $E_I(T)$ on at least one side of $z$, allowing equality.

Now fix $H$ and let $T$ vary over its horizontal crossers with positive weight in $J$. Use the ordinates $\zeta_T(\xi_H)$ as witnesses. At each such ordinate $y$ the rectangles $U$ with $X_U\supseteq X_H$ and $y\in Y_U$ have total weight in $J$ at most $hW$, by~\eqref{eq:virtual}. Thus the same argument gives the bound $2hW$ for the horizontal crossers through any given point.

\paragraph{Controlling the depth in a cell.}\label{sec:peel}

We will use both directions of crossing. Until the end of the proof of Proposition~\ref{prop:depth}, $d$ denotes a direction, with $+$ for vertical and $-$ for horizontal. Let $J_+(R)=Y_R$ and $J_-(R)=X_R$. We say that $S$ \emph{spans} $T$ in direction $d$, and write $S\arr{d}T$, if
\[
            J_d(S)\supsetneq J_d(T)\qquad\text{and}\qquad
            J_{-d}(S)\cap J_{-d}(T)\ne\varnothing.
\]
This is a crossing in direction $d$ if also $J_{-d}(S)\subsetneq J_{-d}(T)$. We record three observations.
\begin{enumerate}[label=(\roman*),ref=(\roman*),leftmargin=2.1em,itemsep=2pt,topsep=3pt]
\item\label{obs:side} If $S\arr{d}T$, then at least one endpoint of $J_{-d}(S)$ belongs to $J_{-d}(T)$, since $S$ does not contain $T$. If the pair is not a crossing, then $J_{-d}(S)$ also contains an endpoint of $J_{-d}(T)$, so $S$ contains a side of $T$ parallel to direction $d$.
\item\label{obs:sign} If $S\arr{d}T$ is a crossing and $S,T$ have positive weight in different children of the same cell, then $S$ is in the left child for $d=+$ and in the right child for $d=-$. This follows from Lemma~\ref{lem:adjacent} applied to $S,T$ when $d=+$ and to $T,S$ when $d=-$.
\item\label{obs:corner} If $S$ and $T$ intersect and $T$ contains no corner of $S$, then $S\arr{d}T$ for some $d$. Indeed, on at least one axis neither endpoint of the projection of $S$ lies in the projection of $T$, so the former interval strictly contains the latter.
\end{enumerate}

We next bound the depth of the rectangles with labels in a cell. Each positive weight assigned to a single label on a rectangle is called a \emph{piece}. A piece $U$ belongs to each cell containing its label $\lab(U)$. We refer to the weight given by Lemma~\ref{lem:adjacent} as its original weight.

The two halves of a cell are called siblings. Write $I'$ for the sibling of $I$ and give $I$ the sign $e(I)=+$ if it is a left half and $e(I)=-$ if it is a right half. By~\ref{obs:sign}, a crossing from $I$ to $I'$ can only be in direction $e(I)$.

Process the scales $W=D/2,D/4,\ldots,\eps$ in this order. Let $\F_W$ be the family of pieces present at the beginning of scale $W$, so $\F_{D/2}$ consists of all the pieces. At a given point the depth in a cell is the sum of the original weights of the pieces present in the cell whose rectangles contain the point. The depth in the cell is the maximum over all points.

Let $I$ be a cell of width $W>\eps$ and sign $+$. Remove the pieces of $H$ present in $I$ if there is a point $P_H\in H$ such that among the pieces in $\F_W$ in $I$ through $P_H$, those meeting the top side of $H$ have total weight greater than $4W$ and those meeting its bottom side also have total weight greater than $4W$. The two groups may overlap. For each such $H$ fix a point $P_H$ and denote its second coordinate by $y_H$. We mark the two points
\begin{equation}\label{eq:marks}
                        (\min X_H,y_H),\qquad(\max X_H,y_H).
\end{equation}
For a cell of sign $-$ interchange the two axes. Make all removals at scale $W$ simultaneously. At scale $\eps$ remove all the remaining pieces without choosing marks.

For each removal at scale $W>\eps$ let $m_H$ be the coordinate of $P_H$ in direction $e(I)$, so $m_H=y_H$ for $e(I)=+$. The marks are the endpoints of the segment across $H$ perpendicular to direction $e(I)$ at coordinate $m_H$. They depend on the cell in which the pieces are removed.

\begin{lemma}\label{lem:base}
In a cell $I$ of width $W\le D/2$ the depth is at most $16W$ before removal and at most $8W$ after removal. Let $d=e(I)$. Suppose $W>\eps$ and let $T$ have positive weight in $I$ or $I'$. Let $h=1$ or $h=2$, respectively. The pieces removed in $I$ on rectangles $H$ crossing $T$ in direction $d$ with $m_H\notin J_d(T)$ have total original weight at most $2hW$.
\end{lemma}

\begin{proof}
Suppose first that $d=+$. At a point $P$ order the pieces present in $I$ through $P$ by decreasing top coordinate, breaking ties arbitrarily. In a second list order them by increasing bottom coordinate. In either list the pieces up to and including a given piece on $H$ meet the corresponding side of $H$, since they all contain $P$. Thus every surviving piece belongs to an initial segment of total weight at most $4W$ in at least one of the lists. This gives the bound $8W$ after removal. The same argument works for $d=-$, and at scale $\eps$ no pieces survive. The bound before removal follows from the bound after removal at scale $2W$, using the original depth $D$ at the first scale.

For the second assertion suppose again that $d=+$. We may assume $E_I(T)$ is nonempty. Let
\[
                         u=\min E_I(T),\qquad v=\max E_I(T).
\]
Recall that $E_I(T)$ is defined using all of $\R$. We claim that $X_H$ contains $u$ or $v$ for every $H$ counted in the lemma.

Suppose otherwise. Since $\xi_H\in E_I(T)\cap X_H$, we have $X_H\subset(u,v)$. Write $P_H=(z,y_H)$, so $u<z<v$. If $y_H$ is below $Y_T$, consider the pieces through $P_H$ meeting the top side of $H$ in the removal rule. If $y_H$ is above $Y_T$, consider those meeting the bottom side of $H$. In either case, the rectangle $U$ of each such piece satisfies $Y_U\supsetneq Y_T$ and $z\in X_U\cap X_T$.

If $U$ does not cross $T$ vertically, then $X_U$ extends past an endpoint of $X_T$ and thus contains $u$ or $v$. Otherwise $X_U$ contains its own witness $\xi_U\in E_I(T)$. In either case $X_U$ contains $z$ and a member of $E_I(T)$, so it contains at least one of the points
\[
                 \max\{x\in E_I(T):x\le z\},\qquad
                 \min\{x\in E_I(T):x\ge z\}.
\]
Both exist since $u<z<v$. By~\eqref{eq:virtual}, the weight of these pieces is at most $2hW\le 4W$, contradicting the removal rule.

This proves the claim. Applying~\eqref{eq:virtual} at $u$ and $v$ bounds the total weight by $2hW$. For $d=-$, fix the abscissa $\xi_T$ chosen for $T$ in the cell in which it has positive weight. Replace $E_I(T)$ by
\[
       \{\zeta_H(\xi_T):H\text{ crosses }T\text{ horizontally},\ v_H(I)>0\}.
\]
The horizontal witness estimate following~\eqref{eq:virtual} applies at each of these ordinates. Interchanging the two axes in the preceding argument gives the same bound.
\end{proof}

\subsection{Distributing the weight among the scales}\label{sec:random}

There are two uses of the weight of a piece. Its original weight determines when we remove it. We divide this weight into \emph{portions} at the scales at which the piece is present. These portions determine the random weights of the rectangles.

At a cell $J$ of width $w$ and sign $e=e(J)$ let $\rho_w(U)$ be the weight still available on a piece $U$ in $J$ just before we process scale $w$. If $U$ is removed, assign all of $\rho_w(U)$ to a \emph{base portion} $p_w(U)$. This portion carries the two marks of the removal if $w>\eps$. If $U$ survives, assign a portion $q_w^e(U)$ to this scale and carry the remainder to the next scale. We specify $q_w^e(U)$ below. The portions $q_w^e(U)$ are unmarked. We use the same notation for a portion and its weight. A missing portion has weight $0$. The weights used for removal are always the original weights, even if some or all of the weight of a piece has already been assigned.

Choose $t$ uniformly in $[0,D)$. The \emph{window} of a portion assigned in a cell $J$ of width $w$ is the middle three quarters of the sibling $J'$, taken half-open. A portion of weight $a$ contributes $a/w$ to its rectangle when $t$ belongs to its window and zero otherwise. A smaller cell whose window meets this window must lie in $J'$. The two omitted eighths will limit the number of larger scales that we need to consider.

Let $x_R(t)$ be the sum of the contributions to $R$, and put
\[
        Z=\sum_{R\in\R}x_R(t),\qquad
        B=\frac12\sum_{\substack{S,T\in\R\\S\cap T\ne\varnothing}}x_S(t)x_T(t).
\]
The second sum is over ordered pairs and includes $S=T$. Let $\theta=3/4$. A portion of weight $a$ has expected contribution $\theta a/D$. Since the portions on each rectangle have total weight $1$, we have $\E Z=\theta n/D$. Two portions of weights $a,a'$ at scales $W\ge w$ have windows overlapping in length at most $\theta w$. Their contribution to $\E B$ is at most
\begin{equation}\label{eq:pair}
                       \frac{\theta w}{D}\frac aW\frac{a'}w
                       =\frac{\theta aa'}{DW},
\end{equation}
with an extra factor $1/2$ for a portion paired with itself.

Suppose $W>w$ and the portions at scales $W,w$ are on $S,T$, respectively. Let $I'$ be the cell of the portion on $S$. If their windows meet, the cell of the smaller portion and its sibling both lie in $I$. If $T$ contains a corner of $S$ or a mark of the portion on $S$, we can fix this portion and use the depth bound to estimate the total weight on the possible rectangles $T$. Otherwise, if $S$ and $T$ intersect, $S$ spans $T$ in some direction $d$ by~\ref{obs:corner}. We will then fix $T$ and sum the weights of the possible portions on $S$.

For a rectangle $T$ with $v_T(I)>0$ let $L_I^d(T)$ be the total weight of the portions assigned in $I'$ on rectangles $S$ with $S\arr{d}T$. Omit a marked portion if $e(I')=d$ and $m_S\in J_d(T)$, since $T$ then contains a mark by~\ref{obs:side}. Write
\begin{equation}\label{eq:load}
                         L_I^d(T)=N_I^d(T)+K_I^d(T),
\end{equation}
where the two terms give the contributions of the noncrossing and crossing pairs, respectively. By~\ref{obs:sign}, $K_I^d(T)=0$ unless $d=e(I')$.

\paragraph{How much weight to assign.}\label{sec:weight}

To define $q_w^e(U)$ for a piece $U$ on $R$ in a cell $J$, write $I_1,I_2,\ldots$ for the successive ancestors of $J$, starting with its parent. Let $W_j=2^jw$ be the width of $I_j$. For $d=+,-$ put
\begin{align}
 \mathcal A_d(J)&=\{1\le j\le 3: W_j\le D/2,\quad
                   e(I_i)\ne d\text{ for }1\le i<j\},\label{eq:band}\\
 b_J^d(R)&=\sum_{j\in\mathcal A_d(J)}\frac{L_{I_j}^d(R)}{W_j}.\label{eq:incoming}
\end{align}
We use $I_j$ only if there is no cell of sign $d$ strictly between $I_j$ and $J$. To see why, follow the path from $I_j$ to a smaller cell. We charge an intersection in direction $d$ at the first cell of sign $d$ after $I_j$, or at the last cell if there is no such cell. Figure~\ref{fig:windows} shows an example. Three consecutive steps of the same sign lead to an outer eighth of $I_j$. The window rule then precludes a fourth step before the charge is made.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.84cm,y=.68cm,font=\small]
 \fill[paperblue] (0,3.45) rectangle (8,4.12);
 \fill[sea!25] (9,3.45) rectangle (15,4.12);
 \draw[ink] (0,3.45) rectangle (16,4.12);
 \draw[ink] (8,3.45)--(8,4.12);
 \node[ink] at (4,3.785) {$I'$};
 \node[ink,above] at (12,4.12) {$I$};
 \node[teal] at (12,3.785) {window of the portion in $I'$};
 \draw[dusk,densely dotted] (8,3.45)--(8,2.85) (16,3.45)--(16,2.85);
 \draw[ink] (8,2.18) rectangle (16,2.85) (12,2.18)--(12,2.85);
 \node[dusk] at (10,2.515) {$+$};
 \node[ink] at (14,2.515) {$-$};
 \draw[dusk,densely dotted] (12,2.18)--(12,1.58) (16,2.18)--(16,1.58);
 \fill[sea!16] (12,.91) rectangle (14,1.58);
 \draw[ink] (12,.91) rectangle (16,1.58) (14,.91)--(14,1.58);
 \node[teal] at (13,1.245) {$J\ (+)$};
 \node[dusk] at (15,1.245) {$-$};
 \draw[dusk,densely dotted] (12,.91)--(12,.31) (14,.91)--(14,.31);
 \fill[paperblue] (13,-.36) rectangle (14,.31);
 \fill[rust!55] (12.125,-.36) rectangle (12.875,.31);
 \draw[ink] (12,-.36) rectangle (14,.31) (13,-.36)--(13,.31);
 \node[ink] at (13.5,-.025) {$K$};
 \draw[->,teal] (11.55,1.245) node[left] {first left child on the path} -- (11.96,1.245);
 \draw[->,rust] (11.55,-.025) node[left] {window of the portion in $K$} -- (12.46,-.025);
\end{tikzpicture}
\caption{The portions in $I'$ and $K$ have overlapping windows. To charge a vertical crossing that is not counted at a mark, we follow the path from $I$ to $K$ and stop at $J$, the first cell of sign $+$ after $I$.}
\label{fig:windows}
\end{figure}

Suppose a piece $U$ survives at $J$, and write $e=e(J)$. The quantity $b=b_J^e(R)$ bounds the charge per unit of weight from the larger scales in direction $e$. This charge can apply to all the weight $\rho=\rho_w(U)$ still available, including weight assigned later. To account for it now, we assign a portion of weight $q$ satisfying
\[
                        q\max\{M,b\}=\rho b.
\]
If $b\le M$ this uses only the fraction $b/M$ of the remaining weight. If $b>M$ we use all of it. The choice of $M$ below balances the estimates in Lemmas~\ref{lem:samplepack} and~\ref{lem:load}.

More precisely, we set
\begin{equation}\label{eq:transfer}
 q_w^e(U)=\rho_w(U)\min\left\{1,\frac{b_J^e(R)}{M(J)}\right\},\qquad
 M(J)=\begin{cases}
       23 & \text{if }2w\le D/2\text{ and } e(I_1)=e,\\
       341/4 & \text{otherwise}.
      \end{cases}
\end{equation}
This uses only portions at larger scales and leaves a nonnegative remainder. Since we assign the remainder at removal, the portions of each piece sum to its original weight. When $M(J)=23$, only $I_1$ occurs in~\eqref{eq:incoming} for $d=e$, and $I_1'$ has sign $-e$. Thus in this case $b_J^e(R)$ has no crossing term.

For a cell $J$ of width $w>\eps$ and sign $e$, let $C_J(T)$ be the total weight of portions assigned in $J$ on rectangles crossing $T$ in direction $e$, omitting marked portions with marking coordinate in $J_e(T)$. We use this notation for $T$ with positive weight in $J$ or $J'$. For a target in $J'$ this is just $K_{J'}^e(T)$. For a target in $J$ we will use it to count pairs at the same scale.

\subsection{Counting intersecting pairs}\label{sec:pairs}

We first bound the expected sum of products assuming two estimates on the portions. The first controls crossings within one cell or between siblings. The second controls the charge from larger scales. We verify both estimates in Lemma~\ref{lem:load}.

\begin{lemma}\label{lem:samplepack}
Let $\kappa=39/8$. Suppose that for each cell $J$ of width $\eps<w\le D/2$,
\begin{equation}\label{eq:bounds}
 C_J(T)\le\kappa hw
 \qquad\text{if }v_T(J)>0\ (h=1)\text{ or }v_T(J')>0\ (h=2).
\end{equation}
Suppose also that for every cell $J$ of width $w\le D/2$ and sign $e$, and every $R$ with $v_R(J)>0$, we have
\begin{equation}\label{eq:both}
 b_J^+(R)+b_J^-(R)\le\frac{373}{4},\qquad
 \begin{cases}
    b_J^e(R)\le 32 &\text{if }M(J)=23,\\
    b_J^{-e}(R)\le 32 &\text{otherwise}.
 \end{cases}
\end{equation}
Then
\[
                    \E B\le\frac{1361}{8}\E Z+\frac{n^2\eps}{D}.
\]
\end{lemma}

\begin{proof}
We sum~\eqref{eq:pair} over pairs of portions with intersecting rectangles and overlapping windows. We charge each term to one or both portions, measuring the charge to a portion of weight $a$ in units of $\theta a/D$. In some cases we charge a portion of the same piece at an earlier scale.

\emph{Pairs at the same scale.} If both portions have scale $W$, they are assigned in the same cell, since windows belonging to distinct cells of this scale are disjoint. For two distinct intersecting rectangles that do not cross, there are at least two incidences of a corner of one with the other. Indeed, if one projection contains the other, two corners of one rectangle belong to the other, and otherwise each rectangle contains a corner of the other. Choose two incidences and charge half the term to the owner of each corner. For two different portions on the same rectangle charge half to each portion at one of its corners. A portion paired with itself already has a factor $1/2$, and we charge its term to one corner.

For a crossing at scale $W>\eps$, let $e$ be the sign of the cell $J$ and order the pair so that $S$ crosses $T$ in direction $e$. If the portion on $S$ is marked and $m_S\in J_e(T)$, then $T$ contains both marks, so charge half the term to each mark of the portion on $S$. Otherwise charge the portion on $T$. For a fixed portion on $T$ the latter charge is at most $C_J(T)/W\le\kappa$ by~\eqref{eq:bounds}.

At scale $\eps$, a crossing pair can have positive weight in at most one common cell. Indeed, two common labels in increasing order would contradict Lemma~\ref{lem:adjacent} applied to the larger label of the vertical crosser and the smaller label of the horizontal one. Each weight in the common cell is at most $\eps$ by~\eqref{eq:cell} and the witness argument. Thus~\eqref{eq:pair} bounds the total contribution of these crossings to $\E B$ by $n^2\eps/D$. We set this term aside.

\emph{Charges at corners and marks.} Now consider scales $W>w$, with the portions on $S,T$ in this order. Write $I'$ for the cell of the portion on $S$. If $T$ contains a corner of $S$ or a mark of this portion, charge the whole term to this portion at one such point. This includes the case $S=T$.

We can bound all charges at a corner or mark together. Fix such a point on the portion in $I'$. Let $z$ be the weight of portions through this point assigned in $I'$ and $z'$ the weight through the point assigned at smaller scales inside $I$. By Lemma~\ref{lem:base}, $z'\le 8W$, since the pieces contributing to $z'$ survived removal in $I$. Also $z+z'\le 16W$, since all these pieces survived removal in the common parent of $I$ and $I'$. If this parent is $[0,D)$, we use the original depth $D$ instead. In both bounds we use the fact that the portions of each piece sum to its original weight. Thus the charge at the point is at most
\[
                        \frac{z/2+z'}{W}\le 12.
\]
There are four corners and at most two marks, and only base portions have marks.

\emph{The remaining pairs.} It remains to consider the pairs at scales $W>w$ for which $T$ contains neither a corner of $S$ nor a mark of its portion. We have $S\arr{d}T$ for some $d$ by~\ref{obs:corner}, and the portion on $S$ is counted in $L_I^d(T)$. Follow the cells containing the label of the piece on $T$ from $I$ down to the cell of its portion at scale $w$. Starting with the first child of $I$, take the first cell $J$ of sign $d$ along this path. If there is none, take the last cell of the path.

There are at most three steps from $I$ to $J$. Otherwise the first three steps would all have sign $-d$. They would lead to the first or last eighth of $I$, and at least one more step would follow. Thus the cell of width $w$ and its sibling would both lie in that eighth. The window of the smaller portion would miss the middle $3/4$ of $I$. Thus $I=I_j$ for some $j\in\mathcal A_d(J)$. Charge the term to the portion assigned by this piece at $J$.

Fix a piece $U$ on $T$ and such a cell $J$. Write $e=e(J)$ and let $\rho$ be the weight available on $U$ just before processing $J$. Suppose first that $U$ survives and assigns weight $a$ at $J$. For direction $e$ we may have charged this portion for pairs involving later portions of $U$ as well. Their total weight, including $a$, is at most $\rho$. Summing~\eqref{eq:pair} first over the larger portions from each $I_j'$ and then over these portions of $U$ gives at most
\begin{equation}\label{eq:absorb}
       \frac{\theta}{D}\rho b_J^e(T)
       =\frac{\theta a}{D}\max\{M(J),b_J^e(T)\}
\end{equation}
by~\eqref{eq:transfer}. In particular, no positive term is charged to a portion of weight $0$. For direction $-e$ we stop at $J$ only if the smaller portion itself was assigned at $J$, giving a charge of at most $b_J^{-e}(T)$. Thus the combined charge for these pairs is at most
\[
           \max\{M(J)+b_J^{-e}(T),\,b_J^+(T)+b_J^-(T)\}.
\]
If $U$ is removed at $J$, the base portion is its last portion and the charge is at most $b_J^+(T)+b_J^-(T)$.

Using~\eqref{eq:both}, we obtain the following bounds on the charge to a portion, apart from the term set aside at scale $\eps$.
\[
\begin{array}{lcccc}
 &\text{Corners and marks}&\text{Crossings at the same scale}&
        \text{Larger scales}&\text{Total}\\ \hline
 q,\ M=23     &48&\kappa&23+373/4&1353/8\\
 q,\ M=341/4  &48&\kappa&341/4+32&1361/8\\
 p            &72&\kappa&373/4&1361/8
\end{array}
\]
The sum of $\theta a/D$ over all portions is $\E Z$. This proves the lemma.
\end{proof}

\paragraph{The geometric estimate.}\label{sec:loads}

We now prove~\eqref{eq:bounds} and~\eqref{eq:both}. The main point is to bound the sum of the portions $q_w^d$ on rectangles $R$ crossing $T$ in direction $d$. Each term depends on portions at larger scales on rectangles $S$ spanning $R$ in direction $d$. We show that each such portion is also counted for $T$ and that, for fixed $S$ and $T$, we can pierce all the corresponding rectangles $R$ with two points.

\begin{lemma}\label{lem:propagate}
Let $J$ be a cell of width $w>\eps$ and sign $d$, and let $T$ have positive weight in $J$ or $J'$, with $h=1$ or $h=2$, respectively. Let $\mathcal C$ consist of the rectangles $R$ with $v_R(J)>0$ for which $R\arr{d}T$ is a crossing. For each $j\in\mathcal A_d(J)$,
\begin{equation}\label{eq:double}
       \sum_{R\in\mathcal C}v_R(J)L_{I_j}^d(R)
           \le 2hw\bigl(N_{I_j}^d(T)+2K_{I_j}^d(T)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Fix a portion on $S$ counted in $L_{I_j}^d(R)$ for some $R\in\mathcal C$. Since $S\arr{d}R$ and $R\arr{d}T$ is a crossing, we have
\[
 \begin{aligned}
 J_d(S)&\supsetneq J_d(R)\supsetneq J_d(T),\\
 J_{-d}(S)&\cap J_{-d}(R)\ne\varnothing,\qquad J_{-d}(R)\subsetneq J_{-d}(T).
 \end{aligned}
\]
Thus $S\arr{d}T$. If the portion is marked and $e(I_j')=d$, then $m_S\notin J_d(R)$ and hence $m_S\notin J_d(T)$. Since $J$ and $J'$ are both contained in $I_j$, the portion is counted in $L_{I_j}^d(T)$.

To bound the multiplicity of this portion in~\eqref{eq:double}, fix a coordinate in $J_d(T)$ and combine it with each endpoint of $J_{-d}(S)$. The resulting two points are independent of $R$. Consider any $R\in\mathcal C$ for which the portion is counted in $L_{I_j}^d(R)$. Its projection $J_d(R)$ contains the fixed coordinate. Since $S\arr{d}R$, observation~\ref{obs:side} gives an endpoint of $J_{-d}(S)$ in $J_{-d}(R)$. Thus these two points pierce every such $R$. Figure~\ref{fig:transfer} illustrates the case $d=+$.

If $S\arr{d}T$ is not a crossing, only one of the endpoints belongs to $J_{-d}(T)$, so only one of the points is needed. At each point the sum of $v_R(J)$ over the rectangles of $\mathcal C$ containing it is at most $2hw$ by the witness estimates following~\eqref{eq:virtual}. This proves~\eqref{eq:double}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.87cm,y=.78cm,font=\small]
 \fill[ink!7] (0,1.3) rectangle (9,2.5);
 \fill[teal!9] (3.35,0) rectangle (5.65,4);
 \draw[ink,line width=1.05pt] (0,1.3) rectangle (9,2.5);
 \draw[teal,line width=1.05pt] (3.35,0) rectangle (5.65,4);
 \draw[line width=.9pt,dash pattern=on 5pt off 2pt] (1.4,.65) rectangle (3.95,3.4);
 \draw[line width=.9pt,dash pattern=on 5pt off 2pt] (5.05,.42) rectangle (7.45,3.2);
 \draw[thin,black!65,dotted] (.3,1.9)--(8.7,1.9);
 \node[above,teal] at (4.5,4) {$S$};
 \node[right,ink] at (9,1.9) {$T$};
 \node[above] at (2.25,3.4) {$R_1$};
 \node[above] at (6.72,3.2) {$R_2$};
 \fill (3.35,1.9) circle (2.2pt) node[above left] {$p$};
 \fill (5.65,1.9) circle (2.2pt) node[above right] {$q$};
 \node[left] at (0,1.9) {$y$};
\end{tikzpicture}
\caption{The multiplicity bound for $d=+$. Fix $y\in Y_T$. Every $R$ crossing $T$ vertically with $S\arr{+}R$ contains $p=(\min X_S,y)$ or $q=(\max X_S,y)$. Here $p\in R_1\setminus R_2$ and $q\in R_2\setminus R_1$.}\label{fig:transfer}
\end{figure}

\begin{lemma}\label{lem:load}
The construction satisfies~\eqref{eq:bounds} and~\eqref{eq:both}.
\end{lemma}

\begin{proof}
We proceed by induction in decreasing order of scale. Fix a cell $J$ of width $w$ and sign $e$. Suppose that~\eqref{eq:bounds} holds at all larger scales. We first prove~\eqref{eq:both}.

Fix a point and let $z_j$ be the total weight assigned in $I_j'$ on rectangles containing the point, for $1\le j\le 3$ with $W_j\le D/2$. All pieces contributing to $z_1,\ldots,z_j$ were present in the parent of $I_j$, of width $2W_j$, and survived any removal there. By Lemma~\ref{lem:base}, or by the original depth bound if this parent is $[0,D)$, we have
\[
                         \sum_{i=1}^j z_i\le 16W_j.
\]
Let $Z_j=z_1+\cdots+z_j$. If there are $l$ such ancestors, where $1\le l\le 3$, then
\[
 \sum_{j=1}^l\frac{z_j}{W_j}
     =\frac{Z_l}{W_l}+\sum_{j=1}^{l-1}\frac{Z_j}{2W_j}
     \le 16+8(l-1)\le 32,
\]
since the widths double.

Let $v_R(J)>0$. Each portion counted in $N_{I_j}^d(R)$ is on a rectangle containing two corners of $R$ by~\ref{obs:side}, and no portion is counted in both directions since no rectangle contains another. Applying this bound at the four corners of $R$ and dividing by $2$ gives
\begin{equation}\label{eq:accum}
                 \sum_j\sum_{d=+,-}\frac{N_{I_j}^d(R)}{W_j}\le 64.
\end{equation}
For a single ancestor the bound is $32$. At each ancestor only one direction can contribute a crossing term. By~\eqref{eq:bounds} at $I_j'$ that term is at most $2\kappa W_j$. Hence
\[
           b_J^+(R)+b_J^-(R)\le 64+6\kappa=373/4.
\]
If $M(J)=23$, then $\mathcal A_e(J)=\{1\}$ and $e(I_1')=-e$, so $b_J^e(R)\le 32$. If $M(J)=341/4$ and $I_1$ has width at most $D/2$, the same argument gives $b_J^{-e}(R)\le 32$. At scale $D/2$ both sums are empty. This proves~\eqref{eq:both}, including at scale $\eps$.

Now let $w>\eps$ and fix $T$ as in~\eqref{eq:bounds}. The base portions contribute at most $2hw$ to $C_J(T)$ by Lemma~\ref{lem:base}. For the remaining portions let $\mathcal C$ be as in Lemma~\ref{lem:propagate} with $d=e$. The sum of the available weights of the pieces on $R$ in $J$ is at most $v_R(J)$. Thus by~\eqref{eq:transfer} and Lemma~\ref{lem:propagate} the remaining contribution is at most
\[
 \frac{1}{M(J)}\sum_{R\in\mathcal C}v_R(J)b_J^e(R)
 \le\frac{2hw}{M(J)}\sum_{j\in\mathcal A_e(J)}
                   \frac{N_{I_j}^e(T)+2K_{I_j}^e(T)}{W_j}.
\]
Here $T$ has positive weight in each $I_j$ since both $J$ and $J'$ lie in $I_j$. If $M(J)=23$, the last sum is at most $32$ by the single ancestor bound and the absence of a crossing term. Otherwise it is at most $64+12\kappa$ by~\eqref{eq:accum} applied at the corners of $T$ and the induction hypothesis. Adding the base portions, the two bounds on $C_J(T)/(hw)$ are
\[
 2\left(1+\frac{32}{23}\right)=\frac{110}{23}<\kappa,\qquad
 2\left(1+\frac{64+12\kappa}{341/4}\right)=\frac{1662}{341}<\kappa.
\]
This completes the induction.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:depth} and~\ref{thm:packing}]\label{sec:extract}
By Lemmas~\ref{lem:samplepack} and~\ref{lem:load},
\[
               \E Z=\frac{\theta n}{D},\qquad
               \E B\le\frac{1361}{8}\frac{\theta n}{D}+\frac{n^2\eps}{D}.
\]
For each $t$ we have $Z^2\le 2\nu(\R)B$. Indeed, if two intersecting rectangles have positive weights, keep their sum fixed and vary the two weights. Their contribution to $B$ from the pair and its two diagonal terms is half the square of their sum. All other terms involving them are linear in their weights. Thus we can move all their weight to one of them without increasing $B$. Repeating this until the rectangles of positive weight form a matching and applying Cauchy--Schwarz gives the inequality.

It follows that
\[
       \left(\frac{\theta n}{D}\right)^2
        =(\E Z)^2\le \E Z^2\le 2\nu(\R)\E B
        \le 2\nu(\R)\left(\frac{1361}{8}\frac{\theta n}{D}+\frac{n^2\eps}{D}\right).
\]
Letting $N$ tend to infinity for the fixed family gives $\eps\to 0$. Since $\theta=3/4$, we obtain $n\le (1361/3)D\nu(\R)$. This proves Proposition~\ref{prop:depth}. Proposition~\ref{thm:packing} follows from Lemma~\ref{lem:lp}.
\end{proof}

The number $\nu^*(\F)$ is also the optimum of the standard clique relaxation for the unweighted maximum independent set problem on rectangle intersection graphs. Thus the integrality gap of this relaxation is at most $1361/3$. For the connection with Ramsey bounds see Chalermsook and Walczak~\cite{cw}. Gajjala, Raman and Ray~\cite{grr} extended the method of labels and marks to arbitrary nonnegative weights and obtained an integrality gap of at most $2^{18}$. Gajjala, Khan, Raman and Ray~\cite{gkrr} further developed this method to obtain the linear coloring bound used in Section~\ref{sec:ramsey}.

\subsection{From fractional piercing to piercing}\label{sec:round}

We now have $\tau^*(\mathcal G)\le A\nu(\mathcal G)$ for every subfamily $\mathcal G\subseteq\F$. By a result of Rao, Eom and Kim~\cite{rek} this already implies $\tau(\F)=O(\nu(\F))$. To obtain the explicit constant in Theorem~\ref{thm:main}, we adapt their argument by using pairs of auxiliary points in place of quadruples and taking a Poisson sample. This allows us to estimate the probability of missing several disjoint rectangles by the van den Berg--Kesten inequality~\cite{bk}.

We draw a sample from a normalized fractional piercing and bound the expected matching number of the family it misses. We then use the fractional bound again on this family. To estimate the expectation, we draw $s$ auxiliary pairs of points independently. Each matching of size $s$ missed by the sample gives $s!$ ways to assign the pairs to its members. For the upper bound, we count the pairings that give disjoint boxes and estimate the probability that the sample misses suitable rectangles containing these boxes.

In this subsection $e$ denotes the base of the natural logarithm. For points $u,v$ in the plane, let $[u,v]_{\mathrm{box}}$ denote the smallest closed axis-parallel rectangle containing $u$ and $v$.

\label{sec:missed}

\begin{lemma}\label{lem:sample}
Let $\F$ be a finite family of closed bounded rectangles and let $\mu$ be a probability measure in the plane with a density such that $\mu(R)\ge 1/r$ for every $R\in\F$, where $r\ge 1$. Let $h>2$, $m=hr$ and let $P$ be a Poisson sample of intensity $\lambda=m\mu$. If $T$ is the matching number of the family missed by $P$, then for every integer $s\ge 1$,
\begin{equation}\label{eq:moment}
                  \E\binom Ts\le\frac{m^{2s}a_0^s}{(s!)^2},
                  \qquad a_0=(h-1)e^{-(h-2)}.
\end{equation}
\end{lemma}

\begin{proof}
Independently of $P$, draw $2s$ independent auxiliary points with law $\mu$ and group consecutive draws into $s$ pairs. Write each pair as $u,v$ in order of increasing first coordinate. We look for a rectangle
\[
                  [u_x,v_x]\times Y_R,\qquad R=X_R\times Y_R\in\F,
\]
containing $u,v$, missed by $P$ and of $\lambda$-mass at least $h-2$. We call such a rectangle a \emph{witness} for the pair. It need not belong to $\F$. The density assumption ensures that the first coordinates of the auxiliary points are almost surely distinct, as are the second coordinates. Given $P$, let $Q(P)$ be the conditional probability that the $s$ pairs have pairwise disjoint witnesses.

Fix a matching of size $T$ missed by $P$. Each of its members has $\lambda$-mass at least $h$. In each member shorten the horizontal projection until the mass is exactly $h$, keeping the vertical projection unchanged. This is possible since $\lambda$ has a density. In each shortened rectangle consider pairs of points for which restricting the rectangle to their horizontal span loses at most two units of mass. The resulting rectangle is a witness for the pair.

For a single shortened rectangle, use as horizontal coordinate the $\lambda$-mass in the rectangle to the left of the point. This sends the restriction of $\lambda$ to Lebesgue measure on $[0,h]$. In increasing order the two coordinates $x,y$ must satisfy
\[
                         0\le x<y\le h,\qquad x+(h-y)\le 2.
\]
This triangle has area $2$. Allowing both orders and dividing by $m^2$, the probability that a given pair lies in the shortened rectangle and satisfies the condition is $4/m^2$. For any $s$ members of the matching the $s!$ assignments give disjoint events, and so do different choices of the $s$ members, since the rectangles of the matching are disjoint. Thus
\begin{equation}\label{eq:pairmass}
                         Q(P)\ge\binom Ts s!\left(\frac4{m^2}\right)^s.
\end{equation}

For the upper bound fix a pair $u,v$ with $u_x<v_x$. Write $S=[u_x,v_x]\times\RR$ and project the sample in $S$ onto the vertical axis. Make the change of coordinate
\[
             y\longmapsto \lambda\bigl(S\cap\{(x,z):z\le y\}\bigr).
\]
If $\lambda(S)<h-2$ there is no witness. Otherwise the image process has rate one on $[0,\lambda(S)]$. Indeed, this continuous cumulative mass function sends the projected measure to Lebesgue measure, even if it is constant on some intervals. The finitely many endpoints of candidate witnesses have images that almost surely contain no sample point. A witness therefore gives an empty interval of length at least $h-2$ containing the image of $u_y$.

Extend the process independently to the whole line. The distances from this image to the nearest sample points on the two sides are independent exponential random variables of mean one. Their sum has density $xe^{-x}$ on $[0,\infty)$, so the probability of a witness is at most
\[
                          \int_{h-2}^{\infty}x e^{-x}\,dx=a_0.
\]

For $s$ fixed pairs the probability of pairwise disjoint witnesses is at most $a_0^s$ by the van den Berg--Kesten inequality~\cite{bk}. Indeed, each pair has only finitely many candidate rectangles, since the vertical projection is chosen from the projections of the members of $\F$. Partition their union according to membership in these rectangles. The indicators that the parts are empty of sample points are independent. The event that a pair has a witness is increasing in these indicators, and pairwise disjoint witnesses certify the $s$ events using disjoint sets of indicators. Iterating the inequality is legitimate since the event that the first $j$ pairs have disjoint witnesses is itself increasing, and the union of their certificates is disjoint from the certificate of the next witness.

To bound $\E Q(P)$ from above, we count the ways to pair the auxiliary points. We claim that any $2s$ labeled points admit at most $\binom{2s}{s}2^s$ pairings with pairwise disjoint boxes $[u,v]_{\mathrm{box}}$. Order the points by their first coordinates, breaking ties by their labels. Call the earlier point of each pair its start and the later point its end. Use three symbols to distinguish a start, an end whose start is at or below it, and an end whose start is above it. Since exactly $s$ positions are starts, there are $\binom{2s}{s}2^s$ possible strings.

These symbols determine the pairing. Indeed, when we reach an end, its mate must be the nearest still unpaired start in the indicated vertical direction. Otherwise some other unpaired start has second coordinate between those of the mates, including the endpoints. Since that start is still unpaired, the first coordinate of its mate is at least the current first coordinate. Hence the two boxes intersect at the point with the current first coordinate and the second coordinate of the other start. The same argument rules out a tie for the nearest start. We can therefore recover each pair in turn, proving the claim.

By exchangeability we may permute the $2s$ auxiliary draws uniformly before forming the pairs. Disjoint witnesses require disjoint boxes. For fixed labeled draws, each pairing corresponds to $2^s s!$ permutations, since the $s$ pairs can be ordered in $s!$ ways and the points of each pair in two ways. For each of the possible pairings the probability of disjoint witnesses is at most $a_0^s$. Thus
\[
                   \E Q(P)\le\frac{\binom{2s}{s}2^s\,2^s s!}{(2s)!}a_0^s
                            =\frac{4^s a_0^s}{s!}.
\]
Combining this with~\eqref{eq:pairmass} proves~\eqref{eq:moment}.
\end{proof}

\label{sec:constant}

\begin{proof}[Proof of Theorem~\ref{thm:main}]

Let $\F$ be a finite family of rectangles and let $k=\nu(\F)$. If $k=0$, then $\F$ is empty. Otherwise, let $r=\tau^*(\F)$. Then $1\le r\le Ak$ by Lemma~\ref{lem:lp}. As in the proof of that lemma, we may assume that the rectangles are closed and bounded. Indeed, the reduction preserves the intersection graph, and any subfamily pierced by one point after the reduction also has a common point before it.

Dividing the weights of an optimal fractional piercing by $r$ gives a probability measure assigning mass at least $1/r$ to every rectangle. Enlarge the rectangles slightly on each side, keeping disjoint rectangles disjoint. Spread each point mass uniformly on a sufficiently small disk about the point so that the disk lies in every enlarged rectangle that originally contained the point. The resulting probability measure $\mu$ has a density and assigns mass at least $1/r$ to each enlarged rectangle. As before, each point piercing some enlarged rectangles can be replaced by a common point of the corresponding original rectangles.

Apply Lemma~\ref{lem:sample} to the enlarged rectangles with $h=32$ and $m=32r$. Let $\F_0$ consist of the original rectangles whose enlargements are missed by $P$. Then $\nu(\F_0)=T$. Put $u=m\sqrt{a_0}=32r\sqrt{31}\,e^{-15}$. Expanding $5^T=(1+4)^T$ and using~\eqref{eq:moment} gives
\[
 \E 5^T=\sum_{s\ge 0}4^s\E\binom Ts
       \le\sum_{s\ge 0}\frac{(2u)^{2s}}{(s!)^2}
       \le\left(\sum_{s\ge 0}\frac{(2u)^s}{s!}\right)^2=e^{4u}.
\]
By Jensen's inequality, $\E T\le 4u/\log 5$, where $\log$ denotes the natural logarithm. It follows from Lemma~\ref{lem:lp} that
\[
                 \E\tau^*(\F_0)\le A\E T\le\beta r,\qquad
                 \beta=\frac{128A\sqrt{31}\,e^{-15}}{\log 5}.
\]

Here $\beta<0.061452721$, since $A=1361/3$, $\sqrt{31}<5.56777$, $\log 5>1.60943$ and $e^{15}>3\,269\,000$. The last two estimates follow by taking the first $12$ terms of the series for $2\operatorname{arctanh}(2/3)$ and the terms of degrees $0$ through $35$ of the exponential series, respectively.

Fix $b>32/(1-\beta)$. We prove by induction on $|\F|$ that $\tau(\F)\le b\tau^*(\F)$. The empty case is immediate. For a nonempty family, since $\E|P|=32r$,
\[
                   \E\bigl[|P|+b\tau^*(\F_0)\bigr]\le(32+b\beta)r<br.
\]
Choose a sample for which $|P|+b\tau^*(\F_0)<br$. Then $\F_0$ is a proper subfamily, since otherwise the second term alone would equal $br$. Replacing the sample points as above and using the induction hypothesis on $\F_0$ proves the assertion.

Letting $b$ decrease to $32/(1-\beta)$ and using $r\le Ak$ gives
\[
                 \tau(\F)\le\frac{32}{1-\beta}\,\tau^*(\F)
                 \le c\,\nu(\F),\qquad
                 c=\frac{32A}{1-\beta}<15\,468. \qedhere
\]
\end{proof}

In particular, $\tau(\F)\le34.1\,\tau^*(\F)$ for rectangles. In contrast, a recent construction of Keller~\cite{keller} shows that the ratio $\tau/\tau^*$ is unbounded for boxes in every fixed dimension $d\ge3$. Indeed, for arbitrarily large $r$ her construction gives a finite point set and boxes each containing at least a $1/r$ fraction of the points, for which every piercing set has size $\Omega(r\log\log r)$. Assigning total weight $r$ uniformly to the point set gives a fractional piercing.

\section{Proof of Theorem~\ref{thm:boxes}}\label{sec:boxes}

Fix $d\ge3$. We first deduce the upper bound from the planar theorem. The rest of this section is devoted to the construction for the lower bound.

\subsection{The upper bound}\label{sec:reduction}

We recall the argument of K\'arolyi~\cite{karolyi}, also presented by Tomon~\cite{Tomon}. We may assume that the boxes are closed and bounded. Indeed, applying the interval reduction of Lemma~\ref{lem:lp} in each coordinate preserves the intersection graph. By the Helly property of boxes, this preserves all subfamilies with a common point, and hence both $\nu$ and $\tau$.

For a nonempty family with matching number $m$, take the smallest right endpoint $t$ in the first coordinate for which the boxes ending at or before $t$ have matching number greater than $m/2$. Split the family at the hyperplane $H=\{x_1=t\}$, as in Figure~\ref{fig:cut}.

The boxes strictly to the left of $H$ have matching number at most $\lfloor m/2\rfloor$ by minimality. The same holds on the right, since a matching there can be combined with a matching of more than $m/2$ boxes ending at or before $t$. For boxes meeting $H$, taking the sections in $H$ preserves the matching number. Indeed, two such boxes intersect precisely when their sections intersect. A piercing set for the sections pierces the original boxes. Consequently, with $f_d(0)=0$,
\begin{equation}\label{eq:cut}
 f_d(k)\le 2 f_d(\lfloor k/2\rfloor)+f_{d-1}(k).
\end{equation}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.96cm,y=.82cm,every node/.style={font=\small}]
  \draw[dusk,dashed] (5,0)--(5,3.72) node[above] {$H$};
  \foreach \x/\y/\w/\h in {.25/.35/1.95/.9,.75/2/1.68/1.08,7.28/.45/1.5/1.22,7.7/2.15/1.45/.92}{
    \draw[dusk,fill=paperblue,line width=.7pt] (\x,\y) rectangle +(\w,\h);
  }
  \foreach \x/\y/\w/\h in {3.05/.25/1.95/.98,3.42/2.35/1.58/1.02,4.21/.87/2.58/1.93}{
    \fill[sea,opacity=.12] (\x,\y) rectangle +(\w,\h);
    \draw[sea,line width=.8pt] (\x,\y) rectangle +(\w,\h);
  }
  \draw[dusk,->] (9.5,1.8)--(10.35,1.8);
  \foreach \x/\y/\z in {10.8/.25/1.23,11.34/.87/2.8,11.88/2.35/3.37}{
    \draw[sea,line width=1.35pt] (\x,\y)--(\x,\z);
    \fill[sea] (\x,\y) circle (1.6pt) (\x,\z) circle (1.6pt);
  }
  \foreach \y in {1.06,2.58}{
    \fill[rust] (5,\y) circle (2.6pt);
    \draw[rust,densely dotted,thick] (10.5,\y)--(12.18,\y);
  }
  \node[dusk] at (1.34,-.23) {left};
  \node[sea] at (5,-.23) {meeting $H$};
  \node[dusk] at (8.22,-.23) {right};
  \node at (11.34,-.23) {sections};
\end{tikzpicture}
\caption{A planar illustration of one cut. The three sections on $H$ are drawn separately on the right. The two indicated points of $H$ pierce all three boxes meeting it. Only the families on the strict sides require further cuts in this coordinate.}
\label{fig:cut}
\end{figure}

We iterate~\eqref{eq:cut} for $d\ge3$. At depth $j$ of this recursion there are at most $2^j$ subproblems of matching number at most $k/2^j$. Thus if $f_{d-1}(m)\le C_{d-1}'m(1+\log_2 m)^{d-3}$ for $m\ge1$, the sections at any one depth cost at most $C_{d-1}'k(1+\log_2 k)^{d-3}$ points. There are at most $1+\lfloor\log_2 k\rfloor$ depths. Starting with Theorem~\ref{thm:main} in dimension two gives the upper bound in Theorem~\ref{thm:boxes}.

\subsection{The construction for the lower bound}\label{sec:overview}

To prove a lower bound on the piercing number it suffices to bound the depth and the matching number simultaneously. Indeed, as in Tomon's construction~\cite{Tomon}, we will use only the inequality
\[
                \tau(\F)\ \ge\ \frac{|\F|}{\dep(\F)}.
\]
The following proposition supplies the examples in dimensions $d\ge3$ for Theorems~\ref{thm:boxes}--\ref{thm:color}.

\begin{proposition}\label{prop:main}
For each fixed $d\ge3$ there is a constant $c_d'>0$ such that for every sufficiently large integer $L$ there exists a nonempty family $\F$ of at most $2^L\binom{L+d-1}{d-1}$ closed bounded boxes in $\RR^d$ satisfying
\[
              \dep(\F)\le L
        \qquad\text{and}\qquad
              \frac{|\F|}{\nu(\F)}\ge c_d' L^{d-1}.
\]
\end{proposition}

\paragraph{Deduction of the lower bound.}
Let $k$ be sufficiently large and take $L=\lfloor\tfrac12\log_2 k\rfloor$. Since $2^L\binom{L+d-1}{d-1}=O_d(\sqrt k(\log k)^{d-1})=o(k)$, the family in Proposition~\ref{prop:main} has matching number $m\le k$. By~\eqref{eq:count}, $\tau(\F)\ge c_d'mL^{d-2}$. Place $\lfloor k/m\rfloor$ translates of $\F$ in disjoint regions. Their matching numbers and piercing numbers add, so
\[
 f_d(k)\ \ge\ \lfloor k/m\rfloor\,\tau(\F)
         \ \ge\ \tfrac12 c_d' k L^{d-2}.
\]
This proves the desired lower bound for large $k$. Decreasing the constant covers the remaining values of $k$.

\paragraph{Choosing the shapes.}
A \emph{shape} is a vector $b=(b_1,\ldots,b_d)$ of nonnegative integers of sum $L$. Partition $\cube$ into dyadic boxes of side lengths $2^{-b_1},\ldots,2^{-b_d}$. Each of the $\binom{L+d-1}{d-1}$ shapes gives a partition into $2^L$ boxes of volume $2^{-L}$. If we take all the boxes, each partition is a matching, and no larger matching is possible by volume. Thus
\[
             \frac{|\F|}{\nu(\F)}=\binom{L+d-1}{d-1}=\Theta_d(L^{d-1}).
\]
This is precisely the ratio we need. However, each point belongs to one box of every shape. We have to reduce the depth from order $L^{d-1}$ to $L$ while keeping the ratio within a constant factor of its original value.

\paragraph{Sampling nearby shapes together.}
Tomon~\cite{Tomon} uses aligned partitions with a large base and samples the boxes independently. The large base ensures that a box of one shape meets many boxes of each other shape. With $t$ steps in the exponent and base $t^{4d}$, the logarithm of the number of boxes in one partition is of order $t\log t$. For a partition of size about $2^L$ this leaves only $\Theta_d((L/\log L)^{d-1})$ shapes.

Using base two gives enough shapes, but now two different shapes may be very close. If we move one unit from one coordinate of a shape to another, every box of the first shape meets just two of the second. Under independent sampling with probability $z$, a surviving box of the first shape misses all survivors of the second with probability $(1-z)^2$. For small $z$ we can therefore combine the two sampled matchings with very few deletions.

We use a hierarchy of random tests. Each test is performed once per cell of a coarser dyadic partition. When a test applies to two intersecting boxes, both boxes lie in the same test cell and receive the same outcome. Nearby shapes share the tests made before they separate in the hierarchy. Only the tests at the step where they separate, or later, can cause one of two intersecting boxes to survive without the other. This allows us to keep a positive proportion of the $\Theta_d(L^{d-1})$ shapes. The total sampling probability will be a small inverse power of $L$. We show that the expected matching number drops by the same factor as the expected number of boxes, up to constants. The depth estimate in Lemma~\ref{lem:depth} is obtained separately, by bounding an exponential moment at each point.

\paragraph{A matching chosen after sampling.}
We use the following observation of Tomon~\cite{Tomon}. For a pair of shapes, space splits into cells in each of which \emph{every} box of the first shape meets \emph{every} box of the second. A matching therefore chooses at most one side in each such cell, as illustrated in Figure~\ref{fig:cross}. The idea of recording a matching by these binary choices is due to Pach and Tardos, as described by Tomon~\cite{Tomon}. We use it locally, recording choices only between shapes that separate at the current step, and only in cells where both shapes have many boxes available. These choices specify the regions passed to the next step.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.86cm,every node/.style={font=\small}]
  \foreach \x in {0,4.45,8.9}{
    \fill[paperblue!45] (\x,0) rectangle +(3.45,2.5);
  }
  \foreach \x in {0,8.9}{
    \fill[sea!28] (\x+.8625,0) rectangle +(.8625,2.5);
    \foreach \i in {1,2,3}{\draw[sea,thick] (\x+.8625*\i,0)--(\x+.8625*\i,2.5);}
  }
  \foreach \x in {4.45,8.9}{
    \fill[rust!30] (\x,1.25) rectangle +(3.45,.625);
    \foreach \i in {1,2,3}{\draw[rust,thick] (\x,.625*\i)--(\x+3.45,.625*\i);}
  }
  \fill[ink] (9.7625,1.25) rectangle +(.8625,.625);
  \foreach \x in {0,4.45,8.9}{\draw[ink,line width=.7pt] (\x,0) rectangle +(3.45,2.5);}
  \node at (1.725,-.42) {shape $b$};
  \node at (6.175,-.42) {shape $c$};
  \node at (10.625,-.42) {both partitions};
\end{tikzpicture}
\caption{The two partitions inside a cell of their common coarsening. Here each side has four boxes, and each of the sixteen intersections has the same volume. The dark region is the intersection of the two highlighted boxes.}
\label{fig:cross}
\end{figure}

There are two sources of dependence. The matching can use all the information from later tests to choose its sides. We bound the number of possible lists of choices and apply a concentration estimate simultaneously to all lists. Also, the groups of shapes at the current step use different, overlapping collections of tests. We compare them by adding the missing tests, each divided by its mean. A missing test cuts every available box into many pieces in some coordinate. Even a matching chosen after the test can only select whole blocks of pieces. This is the key to Lemma~\ref{lem:current}.

\subsection{A random family of dyadic boxes}\label{sec:construction}

We work in $\cube$ and use half-open boxes for the construction. At the end we pass to closed boxes without changing which pairs intersect. Write $\mu$ for volume. For any nonnegative integer vector $b$, let $\Part_b$ be the partition into boxes
\[
       \prod_{i=1}^d [j_i 2^{-b_i},(j_i+1)2^{-b_i}),
             \qquad 0\le j_i<2^{b_i},\quad j_i\in\mathbb Z .
\]
Write $|b|_1=\sum_i b_i$. Shapes have $|b|_1=L$, while the tests will use vectors of smaller sum. The relation $\beta\le b$ is coordinatewise and means exactly that $\Part_b$ refines $\Part_\beta$.

\paragraph{The tree of shapes.}\label{sec:tree}

The root starts with all shapes $b$ with $b_i\ge L/(2d)$ for every $i$. This leaves room for the coarser partitions used in the tests. The root has scale $L$. In general a node $C$ of scale $s$ is a group of shapes, with each coordinate ranging over at most $s$ consecutive integers (at most $L$ at the root). All nodes at a given level have the same scale. Fix a sufficiently large integer $s_*$ depending only on $d$, and put
\[
            \eta=\frac{1}{8d}.
\]
At a node of scale $s>s_*$, define
\begin{equation}\label{eq:parameters}
     a=\lfloor s^{1-4\eta}\rfloor,\qquad
     r=\lfloor s^\eta\rfloor,\qquad
     g=\lfloor a/r\rfloor .
\end{equation}
Remove each shape having a coordinate at distance less than $g$ from a multiple of $a$. Group the remaining shapes according to their vectors
\[
           \big(\lfloor b_1/a\rfloor,\ldots,\lfloor b_d/a\rfloor\big).
\]
These groups are the children of $C$, of scale $a$. Figure~\ref{fig:shapes} illustrates the gaps. Shapes in different children differ by at least $2g$ in some coordinate.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.47cm,y=.4cm,every node/.style={font=\small}]
  \foreach \x in {0,10}{
    \fill[sea!9] (\x+1.45,1.45)--(\x+7.45,1.45)--(\x+1.45,7.45)--cycle;
    \fill[rust!10] (\x+8.55,8.55)--(\x+2.55,8.55)--(\x+8.55,2.55)--cycle;
    \draw[ink!48,dashed] (\x,10)--(\x+10,0);
  }
  \draw[ink!65] (0,0) rectangle (20,10);
  \draw[ink!65] (10,0)--(10,10);
  \foreach \i in {0,...,20}{
    \foreach \j in {0,...,10}{
      \pgfmathtruncatemacro{\ii}{mod(\i,10)}
      \pgfmathtruncatemacro{\sumij}{\ii+\j}
      \pgfmathtruncatemacro{\goodpt}{(\ii>=2)&&(\ii<=8)&&(\j>=2)&&(\j<=8)&&((\sumij<=8)||(\sumij>=12))}
      \ifnum\goodpt=1
        \ifnum\sumij<10
          \fill[sea] (\i,\j) circle (2pt);
        \else
          \fill[rust] (\i-.142,\j-.167) rectangle +(.284,.334);
        \fi
      \else
        \fill[dusk!42] (\i,\j) circle (.92pt);
      \fi
    }
  }
  \foreach \j in {20,25,30}{\node[left] at (0,\j-20) {\scriptsize $\j$};}
  \foreach \i in {20,25,30,35,40}{\node[below] at (\i-20,0) {\scriptsize $\i$};}
  \node at (-1.8,5) {$b_2$};
  \node at (21.1,0) {$b_1$};
\end{tikzpicture}
\caption{A portion of the \emph{shape} lattice for $d=3$, $b_3=120-b_1-b_2$. We illustrate the rule with $a=10$ and $g=2$. Vertical, horizontal and diagonal lines mark multiples of $a$ in the three coordinates. The gray points are discarded. The four colored triangles give four different children.}
\label{fig:shapes}
\end{figure}

Here $a$ is the scale of a child, $r$ is the number of steps by which we coarsen a partition for the current tests, and $g$ separates the children. We need $g/a$ to be small so that we lose few shapes. At the same time we need
\[
       a^{1-3\eta}=o(g)\qquad\text{and}\qquad \sqrt{s}\log s=o(g).
\]
The first inequality lets us control all lists of choices at once in Lemma~\ref{lem:fine}. The second controls the cost of normalizing the missing tests in Lemma~\ref{lem:current}. Both follow from $g=\Theta(s^{1-5\eta})$ and
$(1-4\eta)(1-3\eta)<1-5\eta$, $1-5\eta>1/2$.

At a node of scale $s\le s_*$, keep one arbitrary shape and stop. Discard all nodes with no remaining shape below them. We identify a node $C$ with the set of final shapes in its subtree. In particular, $|C|\le s^{d-1}$ since the first $d-1$ coordinates determine the last.

We will use repeatedly that for every fixed $\delta>0$,
\begin{equation}\label{eq:summable}
             \sum_{s>s_*}s^{-\delta}=o_{s_*\to\infty}(1)
\end{equation}
uniformly in $L$, where the sum is over the nonterminal scales, once per level. Indeed, in reverse order the scales grow at least by the power $1/(1-4\eta)>1$.

\begin{lemma}\label{lem:many}
The number of final shapes is $\Theta_d(L^{d-1})$.
\end{lemma}
\begin{proof}
There are $\Theta_d(L^{d-1})$ initial shapes by subtracting $\lceil L/(2d)\rceil$ from each coordinate and counting compositions. At any one level, the same grid is used in all nodes. For a given coordinate, $O((L/a+1)g)=O(Lg/a)$ values are excluded. Each value occurs in $O_d(L^{d-2})$ initial shapes. Summing over coordinates, we lose $O_d(L^{d-1}s^{-\eta})$ shapes at this level. By~\eqref{eq:summable} we may keep at least half the initial shapes before the terminal step. That step costs a factor of at most $s_*^{d-1}$, a constant depending only on $d$.
\end{proof}

\paragraph{The random tests.}\label{sec:tests}

At scale $s$ our target probability of surviving all tests from this node down is
\[
       Q(s)=s^{-4d^2}.
\]
At a nonterminal node the target for the current step alone is
\begin{equation}\label{eq:target}
       q=\frac{Q(s)}{Q(a)}=(a/s)^{4d^2}=\Theta_d(s^{-2d}).
\end{equation}
We want all children to pass with probability close to $q$. We share each test among all children to which it applies.

At an internal node $C$ take the set $\M$ of all vectors $\beta\in(a\mathbb Z_{\ge0})^d$ such that
\begin{equation}\label{eq:testlevel}
       |\beta|_1=a\big(\lfloor L/a\rfloor-r\big),
       \qquad \beta\le b\quad\text{for some }b\in C .
\end{equation}
For each $\beta\in\M$, define a function $Z_\beta$ by giving every cell of $\Part_\beta$ an independent Bernoulli value, constant throughout that cell, of mean
\begin{equation}\label{eq:theta}
       \theta=q^{1/N},\qquad N=\binom{r+d-1}{d-1}.
\end{equation}
All random variables belonging to different tests or different nodes are independent. The notation suppresses the node when it is understood.

For a child $D$ let $\M_D$ consist of the tests with $\beta\le b$ for some $b\in D$. Writing $u_i=\lfloor b_i/a\rfloor$ for the common indices in $D$, this is equivalent to $\beta_i\le a u_i$ for all $i$. Thus the test applies to every shape in $D$ or to none. Put
\begin{equation}\label{eq:X}
            X_D(x)=\prod_{\beta\in\M_D} Z_\beta(x).
\end{equation}
Every test in $\M_D$ is constant on each box of a shape in $D$. Such a box passes this step precisely when $X_D=1$ on it. A missing test has $\beta_i\ge a(u_i+1)$ for some $i$. Each $b\in D$ has $b_i\le a(u_i+1)-g$ by construction. Thus
\begin{equation}\label{eq:missing}
 \beta\in\M\setminus\M_D
 \quad\Longrightarrow\quad
 \text{there is an $i$ such that } b_i\le\beta_i-g\ \text{for every }b\in D.
\end{equation}
On this axis each such box spans at least $2^g$ test intervals (Figure~\ref{fig:test}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.23cm,y=3.36cm,every node/.style={font=\small}]
  \fill[dusk!7] (0,0) rectangle (8,1);
  \foreach \i in {0,2,3,6}{\fill[sea!26] (\i,.5) rectangle + (1,.5);}
  \foreach \i in {1,2,4,5,7}{\fill[sea!26] (\i,0) rectangle + (1,.5);}
  \foreach \i in {0,...,8}{\draw[ink!72] (\i,0)--(\i,1);}
  \foreach \i in {0,.5,1}{\draw[ink!72] (0,\i)--(8,\i);}
  \fill[ink!75] (2.5,.5) rectangle (3,.75);
  \draw[ink,very thick] (2.5,.5) rectangle (3,.75);
  \draw[ink,->] (2.14,1.08) node[above] {$B$} --(2.74,.77);
  \fill[rust] (4,.21875) rectangle (8,.25);
  \draw[rust,->] (6.75,-.09) node[below] {$B'$} --(6.42,.206);
  \draw[rust,thick] (4,-.04)--(4,-.078)--(8,-.078)--(8,-.04);
\end{tikzpicture}
\caption{A schematic view of a test in two coordinates. Passing cells are shaded green. Box $B$ fits in one passing cell. The test does not apply to $B'$, which spans four horizontal intervals, even though three of the four cells pass.}
\label{fig:test}
\end{figure}

At a terminal node $C$ of scale $s$ with unique shape $b$, simply retain each box of $\Part_b$ independently with probability $Q(s)$. Write $\F_C$ for the random family obtained using only tests at $C$ and below it, including the terminal choices. Thus at an internal node
\begin{equation}\label{eq:family}
       \F_C=\bigcup_{D\text{ child of }C}\{B\in\F_D:X_D|_B=1\}.
\end{equation}
Our sample $\F$ is the family at the root. The families $\F_D$ are mutually independent and independent of the current tests, although the functions $X_D$ may be highly correlated.

\begin{lemma}\label{lem:tests}
At a node of scale $s>s_*$ the number of tests is $O_d(s^{1/2})$, and every test cell has volume $2^{-L+\delta_s}$, where
\[
           ra\le\delta_s<(r+1)a.
\]
For every child $D$ and every $x$,
\begin{equation}\label{eq:pass}
       q\le p_D:=\E X_D(x)\le q\bigl(1+O_d((\log s)/r)\bigr).
\end{equation}
In particular, each box of each final shape belongs to $\F$ with probability between $Q(L)$ and $2Q(L)$.
\end{lemma}
\begin{proof}
The bound on the deficit $\delta_s=L-|\beta|_1$ follows from~\eqref{eq:testlevel}. Since $\beta\le b$ for some $b\in C$, each coordinate of $\beta$ lies within $\delta_s$ of the corresponding coordinate of $b$. These coordinates of $b$ vary over at most $s$ consecutive integers. As $(r+1)a=O(s^{1-3\eta})$, there are $O(s/a)$ possible multiples of $a$ on each axis. The first $d-1$ determine the last, giving $O_d((s/a)^{d-1})=O_d(s^{1/2})$ tests.

Fix $b\in D$. A test in $\M_D$ corresponds to a nonnegative integer vector with entries $\lfloor b_i/a\rfloor-\beta_i/a$ of sum
\[
          J=r+\sum_i\lfloor b_i/a\rfloor-\lfloor L/a\rfloor
            \in [r-d+1,r].
\]
Every such vector is allowed, since $(r+1)a\le L/(2d)\le b_i$ for large enough $s_*$. Therefore
\[
       |\M_D|=\binom{J+d-1}{d-1},\qquad
       1-O_d(1/r)\le |\M_D|/N\le 1.
\]
Independence gives $p_D=\theta^{|\M_D|}=q^{|\M_D|/N}$, proving~\eqref{eq:pass}. Along a path the factors $q$ telescope by~\eqref{eq:target} after including the terminal probability. The product of the error factors is at most two by~\eqref{eq:summable}, increasing $s_*$ if necessary.
\end{proof}

\paragraph{The depth.}\label{sec:depth}

At a fixed point the current tests may all pass. Even in that case the counts contributed by the different children are independent once we condition on the current tests. We use this independence to bound an exponential moment before averaging over the current tests.

\begin{lemma}\label{lem:depth}
The probability that $\dep(\F)>L$ is at most $2^{1-L}$.
\end{lemma}
\begin{proof}
Fix $x\in\cube$ and let $N_C(x)$ count the boxes of $\F_C$ containing $x$. We claim that for every node $C$ at scale $s$,
\begin{equation}\label{eq:depth-moment}
          \E\,2^{(d+1)N_C(x)}\le 1+s^{-2d}.
\end{equation}
At a terminal node the left-hand side is $1+(2^{d+1}-1)Q(s)$, which suffices since the terminal scale is at least $\lfloor s_*^{1-4\eta}\rfloor$ for $L>s_*$.

At an internal node, $N_C(x)=\sum_D X_D(x)N_D(x)$ by~\eqref{eq:family}. Conditional on the current tests, the child counts are independent. By induction the conditional moment is at most
\[
       \prod_D\bigl(1+X_D(x)a^{-2d}\bigr)
            \le 1+2a^{-2d}\sum_D X_D(x).
\]
Indeed, $a^{-2d}\sum_D X_D(x)\le a^{-2d}s^{d-1}=O_d(s^{-d})$, and $e^z\le1+2z$ for $0\le z\le1$. Taking expectations and using~\eqref{eq:pass} gives an upper bound of $1+4a^{-2d}s^{d-1}q=1+O_d(s^{-3d})$. This proves~\eqref{eq:depth-moment} for large enough $s_*$.

Each box is a union of elementary cubes of side $2^{-L}$. Within any such cube the depth is constant. Applying Markov's inequality at one point per cube and taking the union bound gives
\[
        \pr\bigl(\dep(\F)>L\bigr)
             \le 2^{dL}\,(1+L^{-2d})\,2^{-(d+1)L}\le 2^{1-L}.
        \qedhere
\]
\end{proof}

\subsection{Bounding the matching number}\label{sec:packing}

We give a local estimate that can be iterated down the tree. Let a \emph{region} be any union of elementary cubes of side $2^{-L}$ in $\cube$. For a region $U$ define
\[
        P_C(U)=2^{-L}\nu\bigl(\{B\in\F_C:B\subseteq U\}\bigr).
\]
This is the maximum volume of a matching of sampled boxes fully contained in $U$. The requirement of full containment will be important.

\begin{lemma}\label{lem:packing}
There is a constant $A_d$ such that for each node $C$ of scale $s$ and each fixed region $U$,
\begin{equation}\label{eq:pack}
           \E P_C(U)\le A_d Q(s)\mu(U).
\end{equation}
\end{lemma}

Here $U$ is fixed before we sample the subtree at $C$, whereas the matching can depend on the entire sample. In an induction over the tree we would like to split $U$ among the children and apply~\eqref{eq:pack} to each part. We cannot simply let the matching decide on the parts, since their choice could then depend on the very samples to which we apply the induction hypothesis. Instead we describe a collection of possible choices in advance. Lemma~\ref{lem:fine} will allow us to apply the induction hypothesis for each fixed choice before taking the maximum.

\paragraph{Recording the choices.}\label{sec:choices}

Fix an internal node $C$ of scale $s$ and a region $U$. Call a box of a shape in $C$ \emph{eligible} if it lies in $U$, regardless of whether it survives the sampling. Consider two shapes $b,c$ in different children of $C$. For their coordinatewise minimum $h$ and any cell $K$ of $\Part_h$, put
\[
       M=2^{L-|h|_1}=2^{\|b-c\|_1/2}.
\]
Each shape partitions $K$ into $M$ boxes, and $M\ge2^g$ by the separation between the children. Every box on one side meets every box on the other in a set of volume $\mu(K)/M^2$. Indeed, on each axis at most one of the two partitions subdivides $K$. This is the geometry of Figure~\ref{fig:cross}, also used in~\cite{Tomon}.

Set $\rho=s^{-3d}$. Call the triple $(b,c,K)$, with the pair of shapes unordered, \emph{active} if each side contains at least $\rho M$ eligible boxes. For each active triple choose one of the two sides and forbid all its boxes in $K$. For inactive triples forbid nothing. Let $\mathcal A$ be the set of all lists $\omega$ of such choices. For a child $D$, let $W_D(\omega)$ be the union of all eligible boxes with shapes in $D$ that are never forbidden by $\omega$. Define
\begin{equation}\label{eq:V}
          V_D(\omega)= W_D(\omega)\cap\{x:X_D(x)=1\}.
\end{equation}
Given a matching in $\F_C$ inside $U$, forbid an unused side of every active triple. Such a side always exists. Every box in this matching then lies wholly in the corresponding $V_D(\omega)$. Thus
\begin{equation}\label{eq:master}
        P_C(U)\le\max_{\omega\in\mathcal A}Y_\omega,\qquad
        Y_\omega=\sum_D P_D(V_D(\omega)).
\end{equation}

We use only the inclusion of the chosen matching in the regions $V_D(\omega)$. Other boxes may be contained in these regions, even if the list forbids them. Allowing such boxes can only increase the right-hand side of~\eqref{eq:master}.

An active triple accounts for appreciable volume in $U$, which limits the number of choices. An inactive triple contributes little to the overlap between the regions of different children. We make both statements precise.

\begin{lemma}\label{lem:lists}
The number of lists satisfies
\begin{equation}\label{eq:entropy}
      \log|\mathcal A|\le s^{O_d(1)}\,2^{L-g}\mu(U).
\end{equation}
There is a nonnegative function $H_U$, independent of the list and of all tests, such that for every $\omega\in\mathcal A$,
\begin{equation}\label{eq:overlap}
        \sum_D\ind_{W_D(\omega)}\le\ind_U+H_U,\qquad
        \int H_U\,d\mu\le O_d(s^{-d-2})\mu(U).
\end{equation}
\end{lemma}
\begin{proof}
For a fixed pair $b,c$, the cells $K$ are disjoint. Each active one contains at least $\rho\mu(K)\ge\rho\,2^{-L+g}$ volume in $U$. There are at most $s^{2d-2}$ pairs, and each active triple contributes one binary choice. This proves~\eqref{eq:entropy}.

For each inactive triple let $E_b(K),E_c(K)$ be the respective unions of its eligible boxes. Define $H_U$ to be the sum over all inactive triples of the indicators of $E_b(K)\cap E_c(K)$. If a point lies in $j\ge2$ different regions $W_D(\omega)$, select a box witnessing its membership in each. Each of the $\binom j2$ pairs gives a distinct inactive triple counted at the point, proving the pointwise bound.

To estimate the integral, use the equal intersection volumes to write
\[
       \mu(E_b(K)\cap E_c(K))
             =\frac{\mu(E_b(K))\mu(E_c(K))}{\mu(K)}.
\]
For an inactive triple one factor in the numerator is less than $\rho\mu(K)$. Thus the intersection has volume at most $\rho$ times the volume on the other side. Summing over $K$ for a fixed pair gives at most $2\rho\mu(U)$, allowing either side to be sparse. Summing over all pairs gives~\eqref{eq:overlap}.
\end{proof}

\paragraph{Tests below the current node.}\label{sec:fine}

Fix the tests at $C$. Write $\E_{\mathrm{fine}}$ for expectation over all tests strictly below $C$, including the terminal choices. For a fixed list $\omega$, the regions in~\eqref{eq:V} are now fixed, so the induction hypothesis will apply to them. The following estimate allows us to put the maximum over lists outside this expectation at a small cost.

\begin{lemma}\label{lem:fine}
For every realization of the tests at $C$,
\[
   \E_{\mathrm{fine}}\max_{\omega\in\mathcal A}Y_\omega
      \le \max_{\omega\in\mathcal A}\E_{\mathrm{fine}}Y_\omega
                     +s^{-1}Q(s)\mu(U).
\]
\end{lemma}
\begin{proof}
Change just one Bernoulli outcome below $C$, belonging to a cell $J$ of a test partition or to a terminal box $J$. This affects a single child family. Any box whose status changes lies in $J$, since a test applies to a shape only if the shape partition refines the test partition. From an optimal matching for that child before the change, remove the boxes that cease to be available. These are pairwise disjoint and lie in $J\cap U$, so their total volume is at most $\mu(J\cap U)$. The remaining boxes are feasible after the change. Interchanging the two outcomes gives the uniform bound
\[
                     |\Delta_J Y_\omega|\le \mu(J\cap U).
\]
Here and below a cell is indexed by its test and node as well as its location.

Every partition below $C$ has cell volume at most
\[
              2^{-L+O_d(a^{1-3\eta})}=2^{-L+o(g)}.
\]
Indeed, its scale is at most $a$, so Lemma~\ref{lem:tests} applies, and a terminal box has volume $2^{-L}$. The parameters in~\eqref{eq:parameters} give
\begin{equation}\label{eq:compare}
    a^{1-3\eta}=O\bigl(s^{(1-4\eta)(1-3\eta)}\bigr)
       =o(s^{1-5\eta})=o(g).
\end{equation}
The number of partitions below $C$ is polynomial in $s$. There are at most $s$ levels, at most $s^{d-1}$ nonempty nodes per level, and $O_d(s^{1/2})$ partitions per node. Within one partition the quantities $\mu(J\cap U)$ sum to $\mu(U)$. It follows that
\begin{equation}\label{eq:variance}
     \sum_J\mu(J\cap U)^2\le s^{O_d(1)}\,2^{-L+o(g)}\mu(U).
\end{equation}

The bounded differences argument~\cite{McD} gives
\[
  \E_{\mathrm{fine}}\max_\omega\bigl(Y_\omega-\E_{\mathrm{fine}}Y_\omega\bigr)
      \le\left(2\log|\mathcal A|\sum_J\mu(J\cap U)^2\right)^{1/2}.
\]
To see this, expose the independent outcomes one at a time. For fixed $\omega$ the increments of the martingale of conditional expectations have conditional mean zero and conditional range of length at most $c_J=\mu(J\cap U)$. For an increment $T$ with conditionally independent copy $T'$, Jensen's inequality and symmetry give, conditionally on the past,
\[
       \E e^{\lambda T}\le \E e^{\lambda(T-T')}
          \le\cosh(\lambda c_J)\le e^{\lambda^2c_J^2/2}.
\]
Iterating, summing the exponential moments over the lists, and applying Jensen's inequality bounds the expected maximum of the centered variables by
$\lambda^{-1}\log|\mathcal A|+\frac{\lambda}{2}\sum_J c_J^2$. Taking the infimum over $\lambda>0$ proves the displayed bound.

Combining~\eqref{eq:entropy} and~\eqref{eq:variance}, the cost of taking the maximum is at most
\[
           s^{O_d(1)}\,2^{-g/2+o(g)}\mu(U)
                   \le s^{-1}Q(s)\mu(U).
\]
This holds for large $s_*$ since $g=\Theta(s^{1-5\eta})$ and $Q(s)=s^{-4d^2}$.
\end{proof}

\subsection{Comparing the tests at the current node}\label{sec:current}

Write $\E_C$ for expectation over the tests at $C$ alone. If all children used the same tests, we could multiply~\eqref{eq:overlap} by their common indicator and take expectations. To achieve this, we insert each missing test divided by its mean. The geometry of a missing test makes the error small uniformly over the lists.

\begin{lemma}\label{lem:current}
At the current node,
\begin{equation}\label{eq:current}
       \E_C\max_{\omega\in\mathcal A}\sum_D \mu(V_D(\omega))
            \le q\bigl(1+O_d((\log s)/r)\bigr)\mu(U).
\end{equation}
\end{lemma}
\begin{proof}
For $\mathcal J\subseteq\M$ define the random density
\[
        F_{\mathcal J}(x)=\prod_{\beta\in\mathcal J}\frac{Z_\beta(x)}{\theta}.
\]
Then $\E_C F_{\mathcal J}(x)=1$ at every point, and $X_D=p_D F_{\M_D}$. By Lemma~\ref{lem:tests} and $\theta\ge q$,
\begin{equation}\label{eq:density}
      0\le F_{\mathcal J}\le K_s:=\theta^{-|\M|}
           \le\exp\bigl(O_d(\sqrt s\log s)\bigr)=2^{o(g)},
\end{equation}
where $1-5\eta>1/2$ for $d\ge3$.

\paragraph{Inserting a single test.}
Fix a child $D$, a set $\M_D\subseteq\mathcal J\subsetneq\M$, and a test $\beta\in\M\setminus\mathcal J$. We claim that
\begin{equation}\label{eq:insert}
 \E_C\max_\omega\left|
     \int_{W_D(\omega)}F_{\mathcal J}\left(\frac{Z_\beta}{\theta}-1\right)\,d\mu
     \right|
       \le \frac{K_s}{\sqrt{\theta\,2^g}}\mu(U).
\end{equation}

Condition on all tests at $C$ other than $\beta$. Take $i$ from~\eqref{eq:missing} and fix the other $d-1$ coordinates. On this line, group the test intervals into aligned blocks of $2^g$ intervals, each block of length $2^{-(\beta_i-g)}$. By dyadic alignment every box of a shape in $D$ meets the line in whole blocks or misses it. Thus for \emph{every} list $\omega$ the slice of $W_D(\omega)$ consists of whole blocks contained in $U$ (Figure~\ref{fig:blocks}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.35cm,y=.75cm,every node/.style={font=\small}]
  \fill[paperblue] (0,0) rectangle (32,.62);
  \foreach \i in {0,1,3,5,6,7,9,10,11,13,14,15,16,17,18,20,21,22,24,26,27,29,30,31}{
     \fill[sea!58] (\i,0) rectangle +(1,.62);
  }
  \foreach \i in {0,...,32}{\draw[white,line width=.55pt] (\i,0)--(\i,.62);}
  \foreach \i in {0,8,16,24,32}{\draw[ink] (\i,-.12)--(\i,.78);}
  \draw[ink] (0,0) rectangle (32,.62);
  \draw[ink,thick] (0,1.05)--(0,1.22)--(13,1.22)--(13,1.05);
  \draw[ink,thick] (15,1.05)--(15,1.22)--(32,1.22)--(32,1.05);
  \node[ink] at (6.5,1.6) {$U$};
  \node[ink] at (23.5,1.6) {$U$};
  \foreach \i in {0,16,24}{
     \draw[rust,line width=2.6pt] (\i+.12,-.43)--(\i+7.88,-.43);
  }
  \node[rust] at (4,-.98) {available};
  \node[dusk] at (12,-.98) {incomplete};
  \node[rust] at (20,-.98) {available};
  \node[rust] at (28,-.98) {available};
\end{tikzpicture}
\caption{A line parallel to axis $i$ for a missing test, with $2^g=8$. Green intervals pass the test. A region $W_D(\omega)$ can use only whole blocks, and the second block is partly outside $U$. Even a choice made after observing the test cannot pick out the green intervals within a block.}
\label{fig:blocks}
\end{figure}

For a block $I$ with constituent intervals $I_j$, let $w_j$ be the integral of $F_{\mathcal J}$ along $I_j$ on this line. Thus $0\le w_j\le K_s|I|/2^g$. The contribution of $I$ to the integral along the line is
\[
              S_I=\sum_{j=1}^{2^g} w_j(Z_j/\theta-1),
\]
where the $Z_j$ are independent Bernoulli variables of mean $\theta$, since the intervals belong to distinct test cells. Under the conditioning the weights are fixed. By the second moment bound,
\[
     \E\bigl[|S_I|\mid\text{other tests}\bigr]
        \le\left(\frac{1-\theta}{\theta}\sum_j w_j^2\right)^{1/2}
        \le \frac{K_s |I|}{\sqrt{\theta\,2^g}} .
\]
For any list $\omega$, the integral on the line is the sum of $S_I$ over a subcollection of the blocks contained in the slice of $U$. In particular, its absolute value is bounded by the sum of $|S_I|$ over \emph{all} these blocks, regardless of the test outcomes used to choose $\omega$. Their total length is at most the length of the slice of $U$. Taking the maximum, then the conditional expectation, and integrating over the other coordinates proves~\eqref{eq:insert}. No independence between different lines is needed.

\paragraph{Completing the products.}
Insert the missing tests in a fixed order for each child. By~\eqref{eq:density} and $\theta\ge q$, the right-hand side of~\eqref{eq:insert} is at most $2^{-g/2+o(g)}\mu(U)$. There are only polynomially many insertions in $s$, counting all children. The triangle inequality therefore gives
\[
   \E_C\max_\omega
     \sum_D\left|\int_{W_D(\omega)}
               (F_{\M_D}-F_\M)\,d\mu\right|\le s^{-1}\mu(U).
\]
The completed products are identical. Now~\eqref{eq:overlap} gives
\[
 \begin{aligned}
   \E_C\max_\omega\sum_D\int_{W_D(\omega)} F_\M\,d\mu
       &\le \E_C\int F_\M(\ind_U+H_U)\,d\mu\\
       &\le \bigl(1+O_d(s^{-d-2})\bigr)\mu(U).
 \end{aligned}
\]
Here it matters that the same deterministic function $H_U$ works for every list. Finally, $\mu(V_D(\omega))=p_D\int_{W_D(\omega)}F_{\M_D}\,d\mu$. Multiplying the preceding bounds by $\max_D p_D$ and using~\eqref{eq:pass} proves~\eqref{eq:current}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:packing}]
We prove~\eqref{eq:pack} with a scale-dependent factor $A(s)$ and show that it stays bounded. At a terminal node the boxes form a subset of one partition. Each eligible box is kept with probability $Q(s)$, so $A(s)=1$ suffices.

For a fixed list and fixed tests at $C$, the regions $V_D(\omega)$ are independent of all choices below $C$. Induction at scale $a$ gives
\[
        \E_{\mathrm{fine}}Y_\omega
             \le A(a)Q(a)\sum_D\mu(V_D(\omega)).
\]
By~\eqref{eq:master} and Lemmas~\ref{lem:fine} and~\ref{lem:current},
\[
\begin{aligned}
  \E P_C(U)
      &\le \E_C\max_\omega\E_{\mathrm{fine}}Y_\omega+s^{-1}Q(s)\mu(U)\\
      &\le A(a)Q(a)\,q\bigl(1+O_d((\log s)/r)\bigr)\mu(U)
                           +s^{-1}Q(s)\mu(U).
\end{aligned}
\]
Since $Q(a)q=Q(s)$ and $A(a)\ge1$, it suffices to take
\[
             A(s)=A(a)\left(1+C_d''\,\frac{\log s}{r}\right)
\]
for a suitable constant $C_d''$. This product stays bounded uniformly in $L$ by~\eqref{eq:summable}, since $(\log s)/r=O_d(s^{-\eta/2})$. This proves the lemma.
\end{proof}

\subsection{Completing the lower bound}\label{sec:end}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
Write $\F$ for the sample at the root.
Each final shape supplies $2^L$ boxes, each retained with probability at least $Q(L)$. Lemmas~\ref{lem:many} and~\ref{lem:tests} therefore give
\begin{equation}\label{eq:size}
        \E|\F|\ge c\,2^L L^{d-1}Q(L)
\end{equation}
for some $c>0$ depending only on $d$. Applying Lemma~\ref{lem:packing} to the whole cube at the root gives
\begin{equation}\label{eq:nu}
        \E\nu(\F)\le A_d\,2^L Q(L).
\end{equation}
Thus the same small factor $Q(L)$ occurs in both~\eqref{eq:size} and~\eqref{eq:nu}.

Replace $\F$ by the empty family whenever its depth exceeds $L$, and call the resulting family $\F'$. By Lemma~\ref{lem:depth}, the loss in expected size is at most
\[
       2^{1-L}\cdot 2^L\binom{L+d-1}{d-1}
             =o\bigl(2^L L^{d-1}Q(L)\bigr),
\]
while the expected matching number can only decrease. Hence there is a nonempty realization $\F_0$ of $\F'$ with
\[
      \frac{|\F_0|}{\nu(\F_0)}
          \ge \frac{\E|\F'|}{\E\nu(\F')}
          \ge \frac{c}{2A_d}L^{d-1}.
\]
Indeed, the ratio of the expectations is a weighted average of the ratios on nonempty outcomes, with weights proportional to their probabilities times their matching numbers.

Finally, shrink each box about its center by the same factor $1-\xi$ and take its closure. Every nonempty intersection of two of the original half-open boxes has nonempty interior. Mark an interior point of each such intersection. By finiteness, for $\xi>0$ sufficiently small each marked point is still in the interiors of both corresponding boxes. Each new box is contained in its original box, so the matching number is unchanged and the depth cannot increase. The size bound follows from the number of possible shapes. Notice that all boxes still have the same volume.
\end{proof}

The disjoint translates used in Section~\ref{sec:overview} therefore give the lower bound in Theorem~\ref{thm:boxes} even for boxes of equal volume. This completes the proof of Theorem~\ref{thm:boxes}.

\section{Proofs of Theorems~\ref{thm:asym}--\ref{thm:color}}\label{sec:ramsey}

\begin{proof}[Proof of Theorem~\ref{thm:asym}]

Each point of a piercing set meets at most $w$ boxes. Hence Theorems~\ref{thm:main} and~\ref{thm:boxes} give
\[
                  |\F|\le w\tau(\F)\le C_d wk(\log k)^{d-2}.
\]
For $d=2$, Proposition~\ref{thm:packing} gives the upper bound also for $k=1$. For the lower bound take $k$ groups of $w$ rectangles with a common point in each group and with rectangles from different groups disjoint. This proves Theorem~\ref{thm:asym} for $d=2$.

Suppose $d\ge3$ and $k$ is sufficiently large. Put
\[
 L=\min\{w,\lfloor\tfrac12\log_2 k\rfloor\}=\Theta_\delta(\log k).
\]
By Proposition~\ref{prop:main} there is a nonempty family $\F$ of $m$ closed bounded boxes with $a=\nu(\F)$ such that
\[
 a\le m\le 2^L\binom{L+d-1}{d-1}\le k,\qquad
 \dep(\F)\le L,\qquad \frac{m}{a}\ge c_d' L^{d-1}.
\]

As in Tomon~\cite{Tomon}, replace each box by $b=\lfloor w/L\rfloor$ copies. The depth is multiplied by $b$, while the matching number stays the same. We can make the copies distinct by small translations. Indeed, the boxes in the proof of Proposition~\ref{prop:main} can be chosen so that every intersecting pair has intersecting interiors. Small translations then preserve all pairwise intersections and disjointness, and the depth is determined by the intersection graph.

Next place $s=\lfloor k/a\rfloor$ translates of the resulting family in disjoint regions. This time the matching number is multiplied by $s$ and the depth stays the same. The new family has matching number $sa\le k$, depth at most $bL\le w$, and size
\[
              sbm\ge\frac{kw}{4L}\frac{m}{a}
                    \ge\frac{c_d'}{4}kwL^{d-2}.
\]
This proves Theorem~\ref{thm:asym} for large $k$. For bounded $k$, the construction with $k$ disjoint groups suffices in every dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ramsey}]
Taking $k=w=t-1$ in Theorem~\ref{thm:asym} gives the threshold $N_d(t-1,t-1)+1=\Theta_d(t^2(\log t)^{d-2})$. To deduce the estimate for $h_d(n)$, observe that this is the least $k$ for which $N_d(k,k)\ge n$, since we can delete any excess boxes. For $u=\sqrt n/(\log n)^{(d-2)/2}$ we have $\log u\sim\tfrac12\log n$. Hence for each fixed $c>0$,
\[
       \lfloor cu\rfloor^2(\log\lfloor cu\rfloor)^{d-2}
                    \sim 2^{2-d}c^2n .
\]
Taking $c$ sufficiently small and sufficiently large in Theorem~\ref{thm:asym} gives $h_d(n)=\Theta_d(u)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:color}]
For every nonempty graph $G$,
\[
               \frac{|V(G)|}{\alpha(G)}\le\chi_f(G)\le\chi(G).
\]
Indeed, summing the covering inequalities over all vertices counts the weight of each independent set at most $\alpha(G)$ times. The second inequality follows by giving weight one to each color class. Thus it suffices to prove the upper bound for $\chi$ and the lower bound for $\chi_f$.

For the upper bound we use the divide-and-conquer argument described by Tomon~\cite{Tomon}, stopping as soon as a subfamily has at most $w$ members. The case $d=2$ is the theorem of Gajjala, Khan, Raman and Ray~\cite{gkrr}.

Suppose $d\ge3$. Choose a point in the first projection of each box and let $t$ be a median of these points. Each strict side of the hyperplane $H=\{x_1=t\}$ contains at most half the boxes. We can use the same colors on the two sides. The boxes meeting $H$ have the same intersection graph as their sections in $H$, as in Section~\ref{sec:reduction}. We color them separately by induction on $d$.

Repeat the cut on each strict side with more than $w$ boxes. At any one depth of the recursion, boxes in distinct subproblems are disjoint. Thus we can use one palette for all the sections at this depth. By induction a palette of size at most
\[
                    C_{d-1}w(1+\log(n/w))^{d-3}
\]
suffices, using distinct colors if a family of sections has fewer than $w$ members. There are at most $\lceil\log_2(n/w)\rceil$ levels with cuts. All terminal families together need only $w$ additional colors. This proves the upper bound.

For the lower bound let $x=n/w$. If $x$ is bounded, take $w$ boxes with a common point and $n-w$ isolated boxes. The clique alone forces $\chi_f\ge w$. Suppose $x$ is sufficiently large and let
\[
               L=\min\{w,\lfloor\tfrac12\log_2 x\rfloor\}.
\]
Since $w\ge\delta\log x$, we have $L=\Theta_\delta(\log x)$. Proposition~\ref{prop:main} gives a family of $m$ boxes with depth at most $L$ and matching number $a$ such that
\[
              m\le 2^L\binom{L+d-1}{d-1}\le x,
                \qquad \frac ma\ge c_d'L^{d-1}.
\]
Replace each box by $b=\lfloor w/L\rfloor$ copies as in the proof of Theorem~\ref{thm:asym}. The intersection graph $G$ of the resulting family has $bm\le wm\le n$ vertices, clique number at most $bL\le w$ and independence number $a$. Hence
\[
       \chi_f(G)\ge\frac{bm}{a}\ge \frac{w}{2L}\frac ma
               \ge \frac{c_d'}2 wL^{d-2}
               =\Omega_{d,\delta}\bigl(w(1+\log(n/w))^{d-2}\bigr).
\]
Add $n-bm$ boxes disjoint from one another and from all the previous boxes. The lower bound still holds since every fractional coloring of the enlarged graph restricts to one of $G$. Finally, if $\log n\le w\le n^{1-\eps}$, then $\eps\log n\le\log(n/w)\le\log n$, which gives the last assertion.
\end{proof}

\paragraph{Acknowledgments.}
The authors used OpenAI's ChatGPT to develop the proofs and the higher-dimensional construction, check the arguments, and prepare the manuscript and figures. The results were Lean verified. 

\phantomsection
\pdfbookmark[1]{References}{ref-list}

\end{document}